\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdfauthor={Christopher D. Long},pdftitle={Geometric Origin under Central Isogenies and Half-Spin Realization by Deformation}}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}\newcommand{\qp}{\overline{\Q}_p}
\newcommand{\End}{\operatorname{End}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\Ad}{\operatorname{Ad}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}\newtheorem{prop}[thm]{Proposition}
\newcommand{\lab}[1]{\paragraph{#1.}}
\newcommand{\ra}{\mathrm{Ran}}\newcommand{\dg}{\mathcal D}
\newcommand{\ac}{\mathcal A}\newcommand{\rr}{\mathcal R}
\newcommand{\bb}{\mathfrak B}

\newcommand{\Hom}{\operatorname{Hom}}\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\SO}{\mathrm{SO}}

\newcommand{\HH}{\mathrm H}
\newcommand{\DR}{\mathrm{dR}}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\T}{\mathcal T}
\newcommand{\OO}{\mathcal O}

\newcommand{\Bun}{\mathrm{Bun}}
\newcommand{\QC}{\mathrm{QCoh}}
\newcommand{\Vect}{\mathrm{Vect}}
\newcommand{\Loc}{\mathrm{LocSys}}

\newcommand{\Spp}{\mathcal S}
\newcommand{\PP}{\mathbb P}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\GS}{\mathrm{GSpin}}

\newcommand{\one}{\mathbf1}

\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Rep}{\operatorname{Rep}}
\title{Geometric Origin under Central Isogenies\\and Half-Spin Realization by Deformation}
\author{Christopher D. Long}
\date{30 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We propose a proof of the following criterion on a smooth connected projective complex variety. A nonzero semisimple complex local system is of geometric origin if and only if its endomorphism system is of geometric origin and its determinant has finite order. Equivalently, every existing lift through a central isogeny of connected reductive groups preserves geometric origin. On curves a graded symmetric power isolates finitely many spectral parameters. We select the prescribed lift and recover its minuscule representations using the moving Hecke action. Two ordered Hecke operations suffice for the normalization argument. Over a number field we propagate cohomological realization from one fiber of a smooth complete curve when the geometric restriction is semisimple of geometric origin, with arbitrary multiplicities. We apply this to both half-spin representations in every even rank and determine the possible Tate norms for smooth even-dimensional hypersurfaces. Arithmetic realization concerns simple constituents throughout.
\end{abstract}

\paragraph{Guide to the argument.}
Theorem~\ref{central} addresses the projective case of the tensor-factor question of Langer and Simpson \cite[Proposition 2.10 and the question following it]{LS}. We prove the simple-group case on curves in Lemma~\ref{simple}, pass to general groups by finite covers and then vary the curve in Lemma~\ref{test}. Theorem~\ref{transfer} supplies the arithmetic argument. Its first assertion is independent of geometric Langlands. Theorem~\ref{main} combines the two results.

\paragraph{Why keep two moving points?}
A fixed-point formula cannot detect a line with connection on the curve. Appendix~\ref{app} recovers the moving action from the integrated one and constructs a geometric operation after removing an unknown line $U_T$ for each minuscule label $T$. The pair $T,T^\vee$ controls the product $U_T\otimes U_{T^\vee}$, which suffices for the adjoint average. Extracting the twisted system of the prescribed lift then proves that each individual line has finite order. Only parts (i) and (ii) of Proposition~\ref{minuscule} enter Theorem~\ref{central}. Part (iii) records the independent assertion for an arbitrary curve without a chosen dense parameter.

\section{The deformation theorem}\label{sec:first}
Fix a number field $F$ and use $\qp$ coefficients, with lisse systems defined over finite coefficient extensions. Write $\mathcal R_F$ for the representations of $G_F$ all of whose simple constituents are subquotients of $H^i_{\et}(Y_{\bar F},\qp)(j)$ for smooth projective $Y/F$. We call these representations \emph{realized}. This class is closed under tensors, duals, subquotients and extensions by Künneth, duality and the definition. It contains finite-image representations. Membership is detected after finite extension. Indeed a simple module embeds in the induction of a simple quotient of its restriction by Frobenius reciprocity, and induction of a cohomology group is obtained by viewing the variety over the smaller field. The same convention applies over residue fields. In this argument, induction is exact since the index is finite, and an embedding into the induced subquotient is enough. Every realized \emph{simple} representation is de Rham above $p$ and unramified outside finitely many places, by smooth proper comparison, good reduction outside finitely many places and stability under subquotients. These local conclusions will only be used for the simple factors. A coefficient label is an embedding of the current number field into $\qp$, or equivalently a place above $p$ together with an embedding of its completion. We take weights after extending the coefficient field to contain all the images.

A semisimple complex local system is of \emph{geometric origin} if each simple constituent occurs on some dense Zariski open in cohomology of a smooth projective family. We use the dense-open convention of \cite[Definition 2.9]{LS}. Smooth proper families suffice by projective modification and trace after shrinking. We use stability under tensor operations, subquotients and finite-cover descent \cite[Proposition 2.10]{LS}. For constructible complexes we test simple constituents on strata, using the six operations of \cite[Proposition 5.1.7.1]{F}. On a smooth connected base a lisse simple constituent geometric on a dense open is motivic on the base by middle extension.

\paragraph{Allowed links.}
After finite extensions, join two rank-$2n$ orthogonal representations by a lisse orthogonal system $\mathcal V$ on a smooth geometrically connected open curve, with isometries at two closed points. Require finite geometric inertia at the missing points of the smooth completion. Require the complex geometric vector system to be semisimple of geometric origin. Here we restrict to the topological fundamental group before applying a field isomorphism $\qp\simeq\C$ for an embedding $F\hookrightarrow\C$. This condition holds for orthogonal summands of smooth projective cohomology on an open, by comparison and Deligne semisimplicity. Embeddings and coefficient identifications can be chosen link by link. A chain has finitely many links.

\begin{thm}[Transport in every even rank]\label{main}
Let $n\ge1$. Fix a continuous character $\nu$ of the ground field with finite coefficient field, restricted along the chain. After finite extension every vertex admits a $\GS_{2n}$ lift with Clifford norm $\nu$. If the two half-spin modules of such a lift at one vertex are realized, then both modules of every such lift are realized at every vertex, over any field of definition. In particular take $\nu=1$ for $\Spin_{2n}$. No lower bound on the dimension of geometric monodromy is imposed.
\end{thm}

\begin{cor}[Toric starting point]\label{toric}
Suppose at one vertex, after finite extension, the vector representation splits as $\bigoplus_{i=1}^n(\chi_i\oplus\chi_i^{-1})$ with geometric characters, and $\nu$ is geometric. Here geometric for a character means finitely ramified and de Rham above $p$. Both modules are realized throughout the chain if and only if for every coefficient label $\tau$
\begin{equation}\label{eq:toric}
       \mathrm{wt}_\tau(\nu)+\sum_i\mathrm{wt}_\tau(\chi_i)
                 \equiv0\pmod 2 .
\end{equation}
We use $\mathrm{wt}(\Q_p(-1))=1$. If a label fails, simultaneous realization fails at every vertex, even after finite extension.
\end{cor}

\begin{cor}[Hypersurfaces]\label{hyper}
Let $X\subset\PP^{2r+1}$ be a smooth hypersurface of degree $d\ge3$ over a number field, $r\ge1$. Take $V=H^{2r}_{\et,\mathrm{prim}}(X_{\bar F},\qp)(r)$ for odd $d$ and the full twisted middle cohomology for even $d$. For norm $\Q_p(-k)$, the necessary and sufficient parity for realization of both half-spins after finite extension is
\begin{equation}\label{eq:hyp}
 k\equiv
 \begin{cases}
 r(r+1)/2 & d\equiv0\pmod4,\\
 0 & d\equiv1,2\pmod4,\\
 r+1 & d\equiv3\pmod4
 \end{cases}\pmod 2.
\end{equation}
In even degree the result also realizes the spin representation of the odd primitive space by restriction.
\end{cor}

\paragraph{Meaning and limits.}
Corollary~\ref{metabolic} also allows a starting fiber with a Galois-stable maximal isotropic space and arbitrary realized action on that space. The assertion is about actual Galois constituents for each fixed prime. No compatible projector, bounded-dimensional witness or assertion about the origin of extensions follows. A vector representation realized at a single number-field point need not come equipped with a link to a known lift. Establishing such links in general remains a separate problem. The criterion is invariant under finite twisting. For fixed norm and oriented vector representation any two lifts differ by a character with values in $\mu_2$. There can be infinitely many such twists, already for a trivial vector representation over $\Q$ with norm one. Each twist individually has finite image. This work extends the construction in \cite{Q} and gives the arguments needed beyond that special case below.

\section{From the adjoint system to a specified lift}
All curves here are smooth connected projective complex curves. We use the unramified de Rham geometric Langlands theorems in the normalization of Appendix~\ref{app}. We use the spectral action and the two-leg formula \eqref{eq:pair} there. The alternative extraction in Section~\ref{sec:alternative} can be omitted.

\begin{lem}[Simple group]\label{simple}
Let $G$ be a simple simply connected complex algebraic group and $e:\pi_1(C)\to G(\C)$ Zariski dense. If $E=\Ad e$ is of geometric origin, so is $T_e$ for every finite-dimensional algebraic representation $T$ of $G$.
\end{lem}
\begin{proof}
For a centerless group the adjoint representation is faithful and tensor-generates. Indeed the coefficients of any faithful representation and its dual generate the coordinate ring, by closed immersion into a general linear group. Each simple coefficient space thus occurs in a finite sum of tensor words, by reductivity. Assume $\Gamma=Z(G)\ne1$. For every nonzero class of the weight lattice modulo roots take a shortest representative in an invariant Euclidean metric and move it to the dominant chamber. Pairing at least two with a positive coroot would shorten the representative by subtracting its root. Thus all nontrivial central characters occur on nontrivial minuscule irreducibles, in every root length convention. Their sum is faithful since a nontrivial irreducible has finite central kernel. We need only recover these labels for the given $e$.

\paragraph{A complex supported on finitely many gerbes.}
The genus $h$ is at least two. Put $B=\Ad$, $b=\dim G$, $H=G^\vee$ (adjoint), $Z=\Loc_G(C)$ the derived de Rham stack, $\mathcal R=\QC(Z)$ and $\mathcal A=\mathrm{DMod}_{1/2}(\Bun_H(C))$. Write $\mathcal B$ for the universal adjoint system. Pass between flat bundles and complex representations by Riemann--Hilbert on the proper curve. Throughout, $a$ denotes a framed point when used as a map from $\operatorname{Spec}\C$. In ordinary de Rham degrees form
\[
 L=R\Gamma_{\DR}(C,E^\vee\otimes\mathcal B),\qquad
 d=(2h-2)b^2,\qquad A=\Sym^{d+1}L .
\]
On derived affine tests the relative Spencer resolution gives a two-term de Rham calculation. The differential is linear over the test base, not in general over the curve. The filtration by form degree has vector bundle graded terms with shifts. Proper smooth pushforward of those terms is perfect and commutes with derived base change, hence so does $L$. The Koszul symmetric power is a retract of the ordered tensor power over $\C$.

The adjoint $E$ is simple because its submodules would be Lie ideals. At a complex point $a$, a nonzero map in either direction between $E$ and $B_a$ is an isomorphism by equality of dimensions. This includes nonsemisimple $B_a$. Otherwise only $H^1$ survives by duality, of dimension $d$ by the Euler characteristic. The exterior power of order $d+1$ then vanishes. In the isomorphic case the symmetric power has a nonzero degree-zero term in cohomology, by splitting over the field. Consequently
\begin{equation}\label{eq:support}
              a^*A\ne0\quad\Longleftrightarrow\quad B_a\simeq E.
\end{equation}

Any intertwiner here conjugates the two algebraic monodromy groups. The one at $a$ lies in $\Ad G$ and has its full dimension, so equals $\Ad G$ by connectedness. Thus the intertwiner normalizes $\Ad G$. Its induced automorphism, modulo inner automorphisms, lies in the finite diagram group. Conjugacy downstairs lifts to conjugacy by an element of $G$ after choosing a preimage. Fixing an actual projected representation leaves at most $|\Hom(\pi_1(C),\Gamma)|$ lifts, by taking pointwise ratios. In genus $h$ the resulting bound is $|\mathrm{Out}(G)|\,|\Gamma|^{2h}$. This includes the six diagram choices in type $D_4$. Every lift is dense since the isogeny is finite and $G$ is connected. Its stabilizer is $\Gamma$.

\paragraph{Choosing the support summand.}
The stack of flat bundles is locally of finite presentation with affine finite-type diagonal. For the diagonal, horizontal isomorphisms of two flat bundles in a faithful representation are given by horizontal sections and their inverses, with the defining tensors preserved. The tangent complex $R\Gamma_{\DR}(C,\Ad a)[1]$ at any of these points has only degree zero by density and duality \cite[\S3.2]{G}. Hence they have smooth classical Deligne--Mumford neighborhoods by the cotangent criterion. In detail, the finite-presentation cotangent complex is perfect here and Tor-amplitude $[0,0]$ is open. Infinitesimal automorphisms and obstructions vanish. On this smooth locus the derived structure is classical and the diagonal is unramified. The support of the perfect $A$ misses the closed complement of this locus by derived Nakayama on finite-type charts. On each quasi-compact étale chart in it, the pullback of each framed point is étale of finite type over $\C$, a finite set of closed points. They exhaust the support on that chart by the Jacobson property. Thus the support is closed, and each of its finitely many residual gerbes is separately closed in $Z$. Indeed each inverse image in the charts is closed, and the support itself is closed in $Z$.

Restrict $A$ to the open deleting all gerbes except that of $e$ and glue to zero on the complement of the gerbe of $e$. On the overlap the complex vanishes. The resulting perfect $A_e$ is a summand since the sum of the analogous constructions maps isomorphically to $A$ on this open cover. No idempotent on the reduced fiber has been lifted through a nonsplit thickening. We have $e^*A_e\ne0$ and
\[
                    A_e\in\operatorname{Thick}_{\mathcal R}(e_*\C).
\]
Indeed near the finite support a finite chart cover bounds the amplitude and powers of the ideal killing the coherent cohomologies. The ideal filtrations and truncation reduce to pushforwards of representations on $B\Gamma$. The \emph{framed} point $e$ pushes forward the regular representation there, containing every irreducible. It is finite over the stack and its pushforward is perfect since the gerbe sits in the smooth locus. This argument gives thick generation without splitting the infinitesimal neighborhood.

\paragraph{Testing nonvanishing.}
Use \cite[\S6.1, Theorem 6.1.3(1),(4)]{GR} with the full unramified equivalence \cite{GLV}. For the low-genus cases see also \cite[\S0.2.8]{GLV}. Density excludes reduction to a proper parabolic. The underlying nonzero holonomic eigenobject $F_e$ has spectral action by $e^*$ since the underlying-object functor is induced by $e_*$ with the projection formula. Choose a bundle $P$ detecting it by exceptional pullback, using a smooth stratum of a nonzero restriction to a finite-type chart. In the theta trivialization put $\delta_P=P_!\C$. The point map is schematic and quasi-compact over finite-type charts by the affine diagonal. Holonomic !-pushforward there glues by smooth base change. On each finite-type open containing $P$, adjunction computes the maps to $F_e$ by $P^!F_e$. The identifications are compatible under enlargement of the open, and such opens are cofinal. Thus $\delta_P$ is locally holonomic of geometric origin and $\operatorname{RHom}(\delta_P,F_e)\ne0$. For any perfect $R$ with $e^*R\ne0$, dualizability gives
\[
 \operatorname{RHom}(R\ast\delta_P,F_e)
       \simeq(e^*R)^\vee\otimes\operatorname{RHom}(\delta_P,F_e)\ne0 .
\]
In particular $M=A_e\ast\delta_P\ne0$. This does not assume motivicity of $F_e$.

\paragraph{The adjoint from two legs.}
Write $U_T$ for the shift-free line of Proposition~\ref{minuscule}(i), and $\HH_T^0$ for the moving operation tensored on its output with $(U_T^{-1})^!$. At this stage we use geometricity only for $\HH_T^0$. For one nontrivial minuscule $T_0$ the differential embeds $B$ as a summand of $T_0^\vee\otimes T_0$ by simplicity and reductivity. Its two factors are minuscule. Apply the two operations with lines removed, and then pull back along the diagonal. By \eqref{eq:pair} the result is the operation for $T_0^\vee\otimes T_0$ tensored with the inverse of the product line. Part (ii) of the proposition proves that this product is finite. Restoring it and splitting the adjoint summand proves that $\HH_B$ preserves local bounded holonomicity and geometric origin. This avoids applying a minuscule orbit calculation to $B$.

Formula \eqref{eq:average} with $D=(E^\vee)^![-2]$ identifies the action of $L$ with the corresponding average of $\HH_B$. Thus $M$ is a retract of $d+1$ ordered integrations from $\delta_P$. Each integration is over the proper curve $C$. The projector defining the graded symmetric power acts on the spectral side. The subsequent projector onto the support at $e$ is the one obtained by gluing. Simple constituents of either retract are geometric because those of the ambient complex are. We require no algebraic correspondence for either projector.

\paragraph{Extraction with the line still present.}
Fix any of the required minuscule labels $T$. The operation $\HH_T(M)$ is nonzero. Otherwise the left side of \eqref{eq:pair} for $T'=T^\vee$ would vanish, although its right side contains $M\boxtimes\one_C$ by coevaluation and normalized trace. Tensoring by an invertible line preserves nonvanishing, so $\HH_T^0(M)\ne0$. Choose a bundle $Q$ detecting it, by first restricting to a nonzero smooth stratum on a finite-type chart and then taking a point. The complex
\[
 J=(Q\times{\rm id})^!\HH_T^0(M)
\]
on $C$ is nonzero, bounded holonomic and geometric by part (i).

Apply the exact functor $R\mapsto(Q\times{\rm id})^!\HH_T^0(R\ast\delta_P)$ to the thick generation of $A_e$. Write $K_e=e_*\C\ast\delta_P$ and $W_T=T_e\otimes U_T^{-1}$. On the generator $e_*\C$ the result is
\[
                   (Q^!K_e)\otimes W_T^!
\]
by \eqref{eq:moving} and the framed projection formula in Appendix~\ref{app}. The complex of vector spaces $Q^!K_e$ could be unbounded. It follows first that $J$ belongs to the localizing subcategory generated by $W_T^!$. Both $J$ and $W_T^!$ are compact on the smooth finite-type curve. The ind-completion of the thick span of a compact object embeds fully faithfully, as one sees by computing maps from its compact generators. Its essential image is the localizing span, so $J$ is in the thick span. Long exact sequences and retracts place all its simple cohomology factors among those of $W_T^!$. Density makes $T_e$ simple and a line twist preserves simplicity. Since $J\ne0$, this proves geometric origin of $W_T$.

\paragraph{Recovering the individual line.}
The determinant of $T$ is trivial since $G$ is connected semisimple. Consequently
\begin{equation}\label{eq:detline}
              \det W_T=(\det T_e)\otimes U_T^{-\dim T}
                        =U_T^{-\dim T}.
\end{equation}
The left side is a geometric line by tensor closure, hence finite by \cite[Corollaire 4.2.9(a)]{Del} and the surjection on fundamental groups from a dense open. The power map on $\C^\times$ has finite fibers, so $U_T$ is finite too. A finite line occurs in the direct image of the unit from a finite étale cover. Tensoring $W_T$ by it recovers $T_e$ with geometric origin. This holds for every chosen label, completing the proof by tensor generation. The product calculation by itself would allow two inverse lines of infinite order. It is the determinant in \eqref{eq:detline} that rules this out.
\end{proof}

\subsection{A second extraction by cutting with parameters}\label{sec:alternative}
The following argument bypasses the localizing-category step and proves that $K_e$ itself is locally bounded holonomic of geometric origin. It uses the same action and moving-kernel input, so it is an independent check of extraction only.

Choose $x\in C$. For each character $\chi$ of $\Gamma$ choose a minuscule $T_\chi$ as above, with $T_1=\one$. For a common multiple $l$ of their dimensions put
\[
 W=\bigoplus_\chi T_\chi^{\oplus l/\dim T_\chi}.
\]
Then $W|_\Gamma$ is $l$ copies of the regular representation. Its evaluation bundle $W_x$ on $Z$ acts by the fixed-point Hecke functor, by \eqref{eq:average} with test $x_*\C$. At the fixed point $x$ the extra twist in $\HH_{T_\chi}^0$ is a one-dimensional vector space, so part (i) alone gives geometric origin for this operation. Thus $(A_e\otimes W_x)\ast\delta_P$ is locally geometric. The multiplicities are needed since one copy of each minuscule need not be regular.

Take an affine smooth étale chart $u:Y\to Z$ near $e$ meeting its gerbe in just one underlying point $y$, with a framing identifying $u(y)$ with $e$. Shrink to delete all other points above it. The chart is representable and separated, using the affine diagonal and separatedness of $Y$. In $Y\times_ZY$ the constant central automorphisms give $|\Gamma|$ disjoint open and closed sections over $Y$, with both projections the identity. Indeed sections of a separated étale morphism are open and closed and the center acts on every $G$-system. Over $y$ they exhaust the fiber of either projection. The rest of the groupoid therefore contributes zero to pull-push of any complex supported at $y$.

Choose a map $u^*W_x\to\OO_Y^{\,l}$ whose central translates at $y$ jointly give an isomorphism onto $\prod_{g\in\Gamma}\C^l$, using evaluation at the identity in each regular copy. Such a map extends locally by trivializing the bundle. Tensor with $u^*A_e$ and use adjunction to obtain
\[
            A_e\otimes W_x \longrightarrow
                           u_*\big((u^*A_e)^{\oplus l}\big).
\]
We check that this is an isomorphism. Both sides are supported at the gerbe, since a bounded coherent complex supported at $y$ is built by finite cones from the skyscraper $k_y$, whose pushforward is $e_*\C$. Pull back along $u$ and use flat base change. The preceding groupoid computation gives the direct sum of the central translates. In each target component undo the invertible action on the $u^*A_e$ factor. What remains is the tensor of its identity with the joint translates of the chosen bundle map, an isomorphism near $y$ by its determinant. Hence it is an isomorphism on the supported complex. Off the support both sides vanish. These computations can all be made on the smooth open, since for complexes built from $k_y$ the pushforward to $Z$ is supported on the closed gerbe.

Take local parameters at $y$, shrinking again to make their common zero scheme exactly $y$. Successive cones of multiplication by the parameters on $u^*A_e$ give $u^*A_e\otimes^{\mathbb L} k_y$. This is a nonzero finite complex of vector spaces pushed forward from $y$ and has a shift of $k_y$ as a summand. Applying the exact derived $u_*$ gives
\[
          e_*\C\in\operatorname{Thick}_{\mathcal R}(A_e\otimes W_x).
\]
We have used the cones of the actual endomorphisms on the chart and then pushed them forward. We did not assume extension of a local parameter to a global spectral function. Acting on $\delta_P$ proves the claim for $K_e$. The preceding nonvanishing test applies to $R=e_*\C$ since its derived fiber has nonzero degree zero. Apply $\HH_T^0$ to $K_e$. Equation \eqref{eq:moving} gives $K_e\boxtimes W_T^!$. Pull back at a bundle detecting $K_e$ and split a nonzero cohomology group of the bounded vector-space factor. This recovers $W_T$, and \eqref{eq:detline} again gives $T_e$.

\section{Central covers and the tensor-factor question}
\begin{thm}[Central isogenies]\label{central}
Let $X$ be a smooth connected projective complex variety.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\arabic{enumi})}}
\item If $S$ is a nonzero semisimple complex local system, it is of geometric origin if and only if $\End S$ is of geometric origin and $\det S$ has finite order.
\item Let $\pi:G'\to G$ be a central isogeny of connected reductive complex groups. If $\rho:\pi_1(X)\to G(\C)$ is of geometric origin in one faithful algebraic representation, then every existing lift $\rho'$ to $G'$ is of geometric origin in every algebraic representation.
\end{enumerate}
The endomorphism criterion and the central-isogeny assertion, as statements for all ranks and groups on a fixed $X$, are equivalent.
\end{thm}

\begin{proof}
Here geometric origin in a representation includes semisimplicity, as in Section~\ref{sec:first}. We spell out why the statement says nothing about an obstruction to the \emph{existence} of a lift.

\paragraph{Monodromy and finite covers.}
The algebraic monodromy of a system of geometric origin has semisimple identity component. For a single smooth proper cohomology use \cite[Corollaire 4.2.9(a)]{Del} on a common smooth open. For a finite list of witnesses the connected closure of the joint monodromy surjects onto each connected closure. Its connected solvable radical projects to a connected solvable normal subgroup in every factor, hence is trivial. Passing to subquotients preserves connected semisimplicity, because each defining flag is preserved by Zariski closure. Removing a proper algebraic subset from a smooth connected complex variety gives a surjection on fundamental groups by general position. It follows also that a rank-one geometric system is finite. This proves the forward implication of (1) together with tensor closure.

Restriction to a finite-index subgroup preserves the identity component of the closure, since finitely many translates cover the original closure. Conversely if a semisimple local system becomes geometric on a connected finite étale cover it was already geometric. Shrink the base so the witnesses upstairs are smooth projective above its full preimage. Finite direct image of their cohomology is cohomology for the composites. The trace divided by the degree splits the pullback unit. These arguments apply also to an arbitrary dominant morphism between smooth irreducible varieties by first taking a multisection, as detailed in Lemma~\ref{test}.

\paragraph{The curve case of (2).}
Let $V$ be the given faithful $G$-module. Let $J'$ and $J$ be the closures of the two actual images. The restriction $J'\to J$ is finite surjective, since finite morphisms are closed. It sends $(J')^\circ$ onto $J^\circ$ by dimension. A connected solvable radical of $(J')^\circ$ maps trivially and cannot lie nontrivially in a finite kernel. Thus $(J')^\circ$ is semisimple, and restrictions of algebraic representations to $J'$ are semisimple since the component group is finite in characteristic zero. This part works in every dimension.

Pass to the connected finite étale cover cutting out the component map, and put $J_1=(J')^\circ$. If $J_1=1$, finite monodromy suffices. Otherwise let $\prod_i G_i\to J_1$ be the simply connected cover with central kernel $Z_0$. On a positive-genus curve the obstruction to lifting the \emph{given homomorphism} is in $H^2(\pi_1(C),Z_0)=H^2(C,Z_0)$ with trivial action by centrality and equality by asphericity. Evaluation on the fundamental class identifies this group with $Z_0$, since $H_1$ is free. A connected cyclic cover of degree divisible by the exponent of $Z_0$ exists by abelianization and multiplies the evaluation by that degree. It kills the obstruction. The resulting image is dense upstairs by finite-index invariance, finiteness of the cover of groups and connectedness. In genus zero the original image was trivial, and in genus one a connected semisimple abelian group is trivial.

Each simple Lie ideal $\Lie G_i$ embeds in $\End V$ by the differential of the composite to $\GL(V)$. Its kernel is zero since the group map has finite kernel in characteristic zero. After the component cover every such ideal is stable under conjugation, including when several simple factors are isomorphic. The action on that ideal is precisely the adjoint of the $i$th lifted representation. Tensor closure and passage to submodules give its geometric origin. Apply Lemma~\ref{simple} to each factor. Every irreducible of the product is an external tensor product, so every algebraic representation pulled back from $G'$ is geometric. Descend the original system through both finite covers. Neither an arithmetic decomposition of multiplicity spaces nor a splitting of the simple factors before the component cover is used.

\paragraph{Higher dimensions.}
For (2) take a general smooth complete-intersection curve through a fixed point meeting the open for the given witnesses. Their restrictions give the hypothesis on the curve, since its fundamental group surjects onto $\pi_1(X)$ and removing the missing points preserves surjectivity. In particular simple constituents upstairs stay simple on the test curve. Apply the curve result to the restricted lift and Lemma~\ref{test} separately to its simple constituents. The zero-dimensional case is immediate.

\paragraph{Equivalence on the original base.}
For (2) implying (1), let $s=\rank S$. The case $s=1$ follows from finite determinant. In higher rank one can avoid changing the base to kill $\det S$ by applying (2) to
\[
 \GL_s\longrightarrow\mathrm{PGL}_s\times\Gm,\qquad
                    A\longmapsto([A],\det A).
\]
It is surjective over $\C$ by rescaling and has kernel $\mu_s$. The direct sum of conjugation on matrices and the scalar character of the second factor is faithful. Downstairs this gives $\End S\oplus\det S$, and $S$ is an existing lift.

Conversely assume (1) on $X$. It suffices to take an irreducible algebraic $G'$-module $T$. The finite central kernel acts by scalars, so $\End T$ and a positive power of $\det T$ descend algebraically to $G$. The faithful representation downstairs tensor-generates, hence both resulting systems are geometric. The descended determinant power is finite, so the determinant itself is finite. Semisimplicity of $T_{\rho'}$ follows from the closure argument above. Apply (1). This implication does not pass to any cover.
\end{proof}

\paragraph{Why existence is separate.}
On an elliptic curve send the two generators to the classes in $\mathrm{PGL}_2$ of
\[
       X_0=\operatorname{diag}(i,-i),\qquad
       Y_0=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right).
\]
Their squares are $-I$ and they anticommute. The projective image is finite, hence geometric. Every choice of preimages in $\mathrm{SL}_2$ has commutator $-I$, so there is no lift on this curve. Restricting to the subgroup generated by the square of the first generator and the second generator removes the obstruction.

\begin{lem}[Testing on varying curves]\label{test}
Let $X$ be smooth connected projective over $\C$, of dimension at least two, and $S$ a simple complex local system on $X$. Use the full family of sufficiently ample smooth complete-intersection curves through a fixed $x\in X$. If $S$ restricts to a system of geometric origin outside a countable union of proper closed parameter loci, then $S$ is of geometric origin.
\end{lem}
\begin{proof}
We first arrange a family containing one chosen geometric witness. The base point will control the multiplicity space even if this witness is singular there.

\paragraph{The parameter and its witness.}
Use ordered tuples of high powers of a very ample system with the single base point $x$. Over a smooth integral parameter open $B$ write $q:Y\to B$ for the family of curves, $u:Y\to X$ for evaluation and $s$ for the section with $us=x$. Bertini and separation of first jets at $x$ give smooth successive cuts. The evaluation is dominant, since a second general point can be imposed while preserving smoothness, and shrinking the parameter open preserves dominance of the integral incidence. Successive topological Lefschetz surjections give $\pi_1(Y_b)\twoheadrightarrow\pi_1(X)$ here. Thus the restrictions of $S$ are simple.

Choose a countable algebraically closed field $k\subset\C$ of definition for the varieties, maps and $x$. Choose a complex parameter $b$ outside the exceptional loci and generic over $k$. This is possible since proper $k$-closed loci also form a countable family. The resulting embedding $k(B)\subset\C$ realizes the curve as the base change of the generic curve. Choose one smooth projective cohomology witness on a punctured open of that fiber. Delete $x$ as well, even if it is a good point. All deleted points are distinct, and the finite list includes the marked section.

Choose a finitely generated integral $k$-algebra inside $\C$ containing coordinates on an affine parameter open and enough coefficients for the deleted points, equations, embedding and morphism of the witness. Localize so it gives a smooth integral $T_0$ dominant over the parameter open, deleted points spreading to disjoint sections, and a smooth projective witness over the complement. Finite presentation gives the projective model, and the nonsmooth locus has constructible image missing the generic point, so its closure can be deleted. The point induced by the inclusion into $\C$ survives these $k$-shrinkings. Since $k$ is algebraically closed, $T=(T_0)_\C$ remains smooth integral. Denote the selected complex point by $t$ and use $q,u,s$ also on $Y_T$. The spreading step uses only the equations of the witness and the punctures. The intertwiner will be used on the selected complex fiber.

\paragraph{The missing section.}
Write $j:Y_T^\circ\hookrightarrow Y_T$ for the punctured family, $H$ for the smooth projective cohomology on it, and $D=u^*S$. At a base point in the selected punctured fiber let $\Pi=\pi_1(Y_T^\circ)$ and $N$ be the \emph{image} of the fiber group. Smooth proper local triviality with finitely many labelled sections gives a topological fiber bundle after deleting them, by isotopy extension. Thus $N$ is normal and $\Pi/N=\pi_1(T)$. No injection of the fiber group is required. The system $D|_N$ is simple by Lefschetz and the surjection from the punctured fiber. The witness gives $D|_N$ as a constituent of $H|_N$, and the latter is semisimple by Deligne on the punctured fiber \cite[4.2.5--6]{Del}. Consequently
\[
 P=\Hom_N(H,D)\ne0
\]
is a local system on $T$, by the conjugation action. The two evaluation maps on $Y_T^\circ$ are
\[
   H\otimes q^*P\twoheadrightarrow D,\qquad
   q^*P\hookrightarrow H^\vee\otimes D.
\]
The first is surjective by simplicity on $N$. For $\gamma\in\Pi$ the action on an intertwiner $f$ is $D(\gamma) f H(\gamma)^{-1}$. Normality preserves the space of intertwiners and $N$ acts trivially on it. The second is the tautological inclusion of the space of intertwiners, with the full base action retained.

Apply ordinary $s^*j_*$ to the injection. This is left exact. Since $D$ and $q^*P$ extend as local systems and punctured transversal disks are connected, $j_*j^*$ recovers them. The ordinary projection formula with a local system follows by local trivialization. Hence
\begin{equation}\label{eq:section}
         P\hookrightarrow (s^*j_*H^\vee)\otimes\underline{S_x}.
\end{equation}
The underlined system is constant. This calculation uses local invariants at a section where the original family need not exist. It neither evaluates $H$ there nor takes invariants of a quotient.

\paragraph{Geometric origin at the section.}
The factor $s^*j_*H^\vee$ is degree zero of $s^*Rj_*H^\vee$, so has geometric simple factors on a dense open by \cite[Proposition 5.1.7.1]{F}, or by the following direct check. By relative duality $H^\vee$ is again smooth projective cohomology up to a constant twist. Compactify its family projectively over $Y_T$ and resolve the pair keeping the open smooth family. Shrink $T$ to make all intersections of the reduced simple normal-crossing boundary components over the marked section smooth over $T$ by generic smoothness, removing images of nondominant strata. This shrinking is now legitimate even if it loses $t$, since the intertwining maps are already defined. At the section the boundary over it has cohomology with geometric simple factors by the resolution by its component intersections and proper base change. Restriction from that cohomology onto $s^*j_*H^\vee$ is surjective. Indeed near the section there is just one smooth deleted divisor. A small punctured product neighborhood retracts onto the punctured disk in the curve fiber. Apply \cite[Theorem 54 and (55)--(56)]{BC} componentwise to the proper resolved map to $Y_T$, with smooth source and smooth base. Its invariant cycle map on the small neighborhood is exactly this surjection. One need not assume that a transverse slice of the total space is regular. These are stalks of the natural restriction map, so the surjection varies over the open.

Thus every simple factor of $P$ is geometric on an open. Pull back a composition series after shrinking. The resulting quotients, tensored by $H$, are subquotients of smooth projective cohomology on a common open by Künneth. The first evaluation surjects onto $D$, which is simple because restriction to the selected punctured fiber is simple and passage to a dense open surjects on fundamental groups. Hence one of these quotients supplies a witness. No semisimplicity of $P$ has been used. For explicit descent take a closed point of this good open over the generic point of $X$. Its residue field is finite over $\C(X)$. The closure becomes finite étale over a dense open of $X$ after shrinking, by generic finiteness and characteristic zero. Restrict the witness there, then apply finite direct image and trace. This proves the lemma. The same proof works from a single parameter generic over the chosen countable field, with a witness there. An arbitrary exceptional slice does not suffice for this argument.
\end{proof}

\begin{cor}[Tensor factors]\label{tensor}
For nonzero semisimple local systems $S_1,S_2$ of finite determinant on $X$, if $S_1\otimes S_2$ has geometric origin then both do. If a nonzero semisimple $S$ has $S^{\otimes m}$ of geometric origin for some $m\ge1$, then $S$ has geometric origin without a determinant assumption.
\end{cor}
\begin{proof}
Embed $\End S_1$ in $\End(S_1\otimes S_2)$ by tensoring with the identity, and interchange the indices. Apply Theorem~\ref{central}. In the power case the determinant to the positive power $m(\rank S)^{m-1}$ is finite by Deligne, and the same endomorphism argument applies.
\end{proof}

This addresses the question on p.~14 following \cite[Proposition 2.10, pp.~12--13]{LS} on projective bases. Their last assertion in that proposition compares two linear systems with isomorphic projectivizations. Here one starts only with geometric origin in the conjugation representation. An infinite-order line and its inverse show why the determinant condition on individual factors matters. For open curves with finite inertia on the factors one can pass to a finite cover killing inertia and fill in. To see the reduction, use residual finiteness of finitely generated linear groups in characteristic zero to kill the nonidentity elements in the finitely many inertia images on a normal finite-index subgroup. The systems then extend and geometric origin descends on an open. The argument does not address general unipotent boundary monodromy. The separate treatment of open curves in \cite{Open} plays no role in this proof.

\section{Arithmetic transfer with multiplicities}
\begin{thm}\label{transfer}
Let $C/F$ be a smooth projective geometrically connected curve. Let $\Spp$ be a lisse system whose complex geometric restriction is semisimple of geometric origin. If $\Spp_a$ is realized at a closed point $a$, then $\Spp_x$ is realized at every closed point $x$. It suffices instead that the complex geometric system be semisimple of finite determinant with endomorphisms of geometric origin.
\end{thm}
\begin{proof}
Apply Theorem~\ref{central} to obtain the last assertion from the first. For the first assertion fix $x$ and choose a common finite extension over which the selected geometric points over $a$ and $x$ are rational. At the end we descend separately to the original residue field of $x$. We continue to denote the enlarged field by $F$. We construct a lisse $\mathcal B$ on all of $C$ whose arithmetic fibers are realized and whose geometric restriction contains all simple types of $\Spp$. Multiplicities need not match.

\paragraph{Obtaining the geometric inclusions.}
Fix an embedding $F\hookrightarrow\C$ and the coefficient isomorphism in Section~\ref{sec:first}. The map from the topological group of the curve to the geometric étale group has dense image. Before applying the coefficient isomorphism, invariant subspaces and intertwining matrices can be detected on this subgroup, since their defining conditions are closed. After restriction to the discrete group, changing coefficients preserves these algebraic conditions. We use the same observation on punctured opens. Removing further points preserves the simple types pulled back from the complete curve, by surjectivity on fundamental groups.

For each distinct complex geometric type $D$ of $\Spp$ choose a smooth projective cohomology witness on a dense open of $C_\C$. By Deligne semisimplicity \cite[4.2.5--4.2.6]{Del}, $D$ embeds in this cohomology there. The assertion holds with complex coefficients since a finite-dimensional semisimple image algebra over $\Q$ stays semisimple under scalar extension in characteristic zero. We may treat the relative dimension strata separately.

\paragraph{Moving the witness to an algebraic parameter.}
Keep the curve fixed. Spread the equations of the family, its projective embedding and the ordered list of missing points over a smooth integral variety $T$ over $\overline{\Q}$. More explicitly, take a finitely generated integral algebra inside $\C$ over $\overline{\Q}$ containing all the coefficients. Localize so the sections are disjoint and the witness is smooth projective over their complement in $C\times T$. The point $t_0\in T(\C)$ defined by the inclusion survives, since it lies over the generic point. Choose $t_1\in T(\overline{\Q})$ and a piecewise smooth path from $t_0$ to $t_1$ in the connected complex manifold $T(\C)$.

Over the path interval the complement of the moving sections is a product up to a homeomorphism respecting the initial slice. Indeed on each short subinterval extend the prescribed velocities at the marked points to a time-dependent vector field supported on disjoint disks, and compose the flows. Compare two local systems on this complement, the cohomology of the spread witness and the pullback of $D$ along the \emph{original} projection to $C(\C)$. Restriction to the initial slice is an equivalence on local systems by homotopy invariance. The given injection thus extends over the interval and restricts to an injection at $t_1$. Because we used the original projection, its source at $t_1$ is precisely $D$ restricted to the new open. This extends the fixed-base spreading argument of \cite[Proposition 3.1.7]{Litt} to moving punctures without spreading any intertwiner.

Descend the finitely many endpoint families and deleted points to a common finite extension and restrict to a common open $j:U\hookrightarrow C$. Write $\mathcal H$ for the direct sum of their smooth proper cohomologies on $U$ with $\qp$ coefficients. Put $\Pi=\pi_1^{\et}(U)$ and $N=\pi_1^{\et}(U_{\bar F})$, with compatible base points. Betti--étale comparison identifies the witness matrices on the discrete group using their common rational cohomology model. Transport the injections back there by the inverse coefficient isomorphism. They intertwine the continuous representations of $N$ by density. This proves occurrence of every needed type in $\mathcal H|_N$, also semisimple by comparison. All matrices involved in these finitely many maps are defined over some finite coefficient extension. No continuity of an abstract field isomorphism is used.

\paragraph{All needed isotypes at once.}
In $\mathcal H$ take the sum $B$ of the geometric isotypic subspaces for the simple types occurring in $\Spp|_N$. This sum is $\Pi$-stable. Indeed $\Pi$ permutes the finite set of types of its own representation $\Spp$ by normality. Since $N$ surjects onto the geometric group of $C$, every type in $B$ is trivial on geometric puncture inertia. Thus $B$ extends lisse to $\mathcal B$ on $C$. Indeed the two arithmetic fundamental groups have the same quotient $G_F$, so the kernel of $\Pi\to\pi_1^{\et}(C)$ equals the kernel of $N\to\pi_1^{\et}(C_{\bar F})$. The latter is normally generated by the geometric puncture inertia groups, by extension of unramified covers of a smooth curve. In particular no new condition on arithmetic Frobenius at a deleted point is imposed. The construction works also if the isotypes are permuted or the arithmetic action on multiplicities is nonsplit. Here semisimplicity of $\mathcal H|_N$ follows by comparison with Deligne semisimplicity, first over the dense topological group and then by continuity.

\paragraph{Fibers omitted by the witness.}
For each family $f:Y\to U$ take a projective closure over $C$ and resolve the pair away from $U$, obtaining $\bar f:\bar Y\to C$ with smooth total space and simple normal crossings reduced boundary. The natural morphism
\[
            R^i\bar f_*\qp\longrightarrow j_*R^if_*\qp
\]
is surjective in ordinary sheaves. The stalk map is restriction from the cohomology of the special fiber to the local inertia invariants by proper base change. Over $\C$ this is the local invariant cycle theorem \cite[Theorem 54 and (55)--(56)]{BC}, applied to each smooth irreducible component of the resolved total space. Constructible comparison identifies the maps, and the topological loop is dense in geometric inertia. The map itself is defined over the number field. More explicitly, over a strict henselization the canonical restriction to the punctured trait gives the stalk map. Under comparison it becomes restriction to the punctured disk. One can check surjectivity first on rational singular cohomology, then extend scalars, since invariants here are kernels of a single monodromy minus the identity. The algebraic morphism on the original curve makes the stalk map equivariant for the residue Galois group. This proves arithmetic surjectivity without choosing a splitting of a decomposition group. For a missing point $t$, make a finite residue-field extension splitting the components of the reduced geometric fiber $Z_t$. For $q\geq0$ let $Z_t^{[q]}$ be the disjoint union of its $(q+1)$-fold intersections of distinct components, indexed in increasing order. The alternating resolution of the constant sheaf gives the equivariant spectral sequence
\[
 E_1^{q,b}=H^b_{\et}(Z_t^{[q]},\qp)
      \Longrightarrow H^{q+b}_{\et}(Z_t,\qp).
\]
Exactness of the resolution is the augmented simplex calculation at each geometric point. The intersections are smooth projective by the resolution of the pair. Thus all simple constituents of the abutment are realized. Descend by the finite-extension argument of Section~\ref{sec:first}. Nilpotent thickenings of the fiber do not affect its étale cohomology.

Left exactness gives $\mathcal B=j_*B\hookrightarrow j_*\mathcal H$. Hence each $\mathcal B_t$ is realized, including at omitted points. Keeping the inclusion into the ambient cohomology is essential. Inertia invariants of a two-dimensional unipotent Jordan block map to zero in its trivial quotient.

\paragraph{Cancellation by evaluation.}
Form
\begin{equation}\label{eq:evaluation}
 P=\Hom_N(B,\Spp|_N),\qquad
        \mathcal B\otimes\underline P\twoheadrightarrow\Spp.
\end{equation}
Normality makes $P$ stable under $u\mapsto\Spp(g)uB(g)^{-1}$. This continuous action is trivial on $N$, hence factors continuously through the profinite quotient $G_F$. The underline denotes pullback along the structure map. To check surjectivity, decompose just the geometric representations as
\[
 B=\bigoplus_i D_i\otimes M_i,\qquad
 \Spp|_N=\bigoplus_i D_i\otimes L_i .
\]
For each $L_i\ne0$ we have $M_i\ne0$. The relevant component is the identity of $D_i$ tensored with $M_i\otimes\Hom(M_i,L_i)\to L_i$, which is onto even when $\dim M_i<\dim L_i$. The full evaluation is $\Pi$-equivariant by its definition, regardless of permutations of the indices. It factors through the filled curve. Taking arithmetic invariants in $P$ could destroy surjectivity. For example a nontrivial constant quadratic character has the same geometric type as the unit, but no arithmetic map from the unit.

The inclusion $\underline P\hookrightarrow\mathcal B^\vee\otimes\Spp$ is a map of lisse systems on $C$. Its fiber at $a$ embeds $P$ into $\mathcal B_a^\vee\otimes\Spp_a$ as a $G_F$-module. Thus $P\in\mathcal R_F$. At $x$, \eqref{eq:evaluation} exhibits $\Spp_x$ as a quotient of $\mathcal B_x\otimes P$ in $\mathcal R_F$. Descent gives the result over the original residue field. No arithmetic splitting or matching of multiplicities has been used.

\paragraph{An independent check at both endpoints.}
Keep the full $\mathcal H$ and put $P_0=\Hom_N(\mathcal H,\Spp)$. It factors through $G_F$ with its conjugation action. The inclusion and evaluation on $U$ induce, for every rational point $t$ of the completed curve,
\[
 P_0\hookrightarrow(j_*\mathcal H^\vee)_t\otimes\Spp_t,\qquad
 (j_*\mathcal H)_t\otimes P_0\twoheadrightarrow\Spp_t .
\]
For the injection use ordinary left exactness and the projection formula. For the surjection the evaluation on $U$ is onto by occurrence of all types. It splits as an $N$-map by geometric semisimplicity. Every geometric inertia group at a missing point lies in $N$, so this particular evaluation remains onto on invariants. Its canonical map is arithmetic even though the chosen splitting need not be. Relative duality treats $\mathcal H^\vee$ by the same special-fiber argument, with Tate twists. Apply the injection at $a$ and the surjection at $x$. This proof does not require a lisse extension of the whole witness or an equality between the dual of invariants and the invariants of the dual.
\end{proof}

\section{Orthogonal transport and the exact obstruction}
\begin{proof}[Proof of Theorem~\ref{main}]
On a link write $\rho$ for the arithmetic vector representation. The map
\[
 (\pi,\mathrm{Nm}):\GS_{2n}\longrightarrow\SO_{2n}\times\Gm
\]
is an isogeny with kernel $\mu_2$. On central scalars the norm is the square. The isogeny has a continuous homomorphic section on a sufficiently small open subgroup over a finite coefficient extension by the local analytic inverse theorem. Indeed shrink within a chart where the map is injective, putting all products of two chosen inverse images inside the chart. Take a product of sufficiently deep congruence subgroups in this smaller neighborhood. In a faithful matrix realization the logarithm is injective sufficiently close to the identity, so the vector subgroup is torsion-free. More precisely, on $1+p^c M_{2n}(\mathcal O)$ for the coefficient integers $\mathcal O$ one may take $c\geq2$, since the exponential and logarithm are inverse there and $\log(g^j)=j\log(g)$. This argument works also at two, and for $n=1$ it is an isogeny of tori. Restrict to the preimage of the product subgroup under $(\rho,\nu)$, which also fixes orientation. Its finite étale cover has a geometrically connected component over a finite extension. Normalize the smooth completion in it. Each geometric inertia group upstairs maps into a conjugate of an original inertia group. Its norm is trivial because $\nu$ comes from the field, and its vector image is both finite and contained in the torsion-free subgroup. Thus the pair is trivial on inertia. Composing with the chosen homomorphic section kills inertia in the lift itself, including any possible central sign. Thus it extends to the complete curve. Lift the two marked points after finite extension. At an individual vertex use the same argument on $G_F$.

On the geometric group the norm is trivial. Write $S=S^+\oplus S^-$ for the full spinor system of the lift, of dimension $2^n$. The Clifford action and the filtered symbol isomorphism, split by antisymmetrization in characteristic zero, give
\begin{equation}\label{eq:clifford}
       \End S\simeq\mathrm{Cl}(\mathcal V)
               \simeq\bigoplus_{j=0}^{2n}\bigwedge^j\mathcal V
\end{equation}
as local systems under conjugation. The identification \eqref{eq:clifford} uses the full Clifford algebra, including the odd part. The pullback to a connected finite cover preserves the identity component of algebraic monodromy. Filling the curve does not change the image, and the original dense-open witnesses pull back to a dense open upstairs. Thus the vector system has semisimple identity component by Deligne, and the right side has geometric origin by tensor closure. The Zariski closure of geometric monodromy upstairs maps finitely onto the vector closure, so is reductive with semisimple identity component. In particular $S$ is geometrically semisimple with finite geometric determinant, even in the torus case. Apply Theorem~\ref{transfer}.

For the same oriented vector and norm, the pointwise ratio of two lifts is a continuous character into the central kernel $\mu_2$. Tensoring by this character preserves realization in both directions. An orientation reversal is implemented over the coefficient closure by a reflection up to an inner automorphism. Conjugation by an odd Clifford unit implements it on the lift, preserves the norm and interchanges the two parity pieces. Thus knowing the full spinor is independent of the isometry at a common vertex. Iterate and descend. An arbitrary square root of $\nu$ itself has never been declared geometric. All restrictions involved can be taken over a common finite extension along a finite chain. The two points on a given cover can be chosen on the same geometric component, since a nonempty connected component of the finite étale cover over the geometric open maps onto it.
\end{proof}

The vector and the full spinor are jointly faithful on $\GS_{2n}$, since the kernel over the vector group consists of scalars and they act on the spinor with exponent one. Thus every algebraic representation of the lift is realized whenever the vector and both spinors are. More generally, for a central isogeny of connected reductive groups over a finite coefficient extension, suppose the projected lisse system has finite geometric boundary inertia and has semisimple complex geometric restriction of geometric origin in a faithful representation. The same small-subgroup construction after base change and a finite cover gives a lift on the completion. For a specified representation upstairs apply Theorem~\ref{central} on the geometric curve and Theorem~\ref{transfer} with a realized starting fiber. Here one must identify projected endpoint representations by group conjugacy. After enlarging coefficients one can lift the conjugating element, and any two lifts of the identified endpoint differ by a character into the finite kernel. Restricting to its kernel suffices for comparison.

\begin{proof}[Proof of Corollary~\ref{toric}]
At the initial vertex choose a hyperbolic frame respecting the character pairs. Indeed an invariant form pairs each non-self-inverse character space perfectly with its inverse space. On each self-inverse space the multiplicity is even by hypothesis and the form splits over an enlarged coefficient field. The preimage of the diagonal torus under the displayed isogeny is a torus, and every full-spinor weight $\xi$ satisfies
\[
                       \xi^2=\nu\prod_i\chi_i^{\epsilon_i},
                      \qquad \epsilon_i\in\{1,-1\}.
\]
Indeed the spin weights are half the signed sum and the central scalar acts once. In each parity class there is at least one weight. To see finite ramification, let $\psi=\xi^2$. On an open subgroup of the field Galois group the image of $\psi$ lies in a neighborhood of one admitting a continuous multiplicative square root by logarithm and exponential, also for $p=2$ after sufficient shrinking. This root is unramified wherever $\psi$ is. Its ratio with $\xi$ on that subgroup is quadratic. A finite extension and a quadratic character introduce ramification at only finitely many places, so $\xi$ is finitely ramified. On sufficiently small local units above $p$, local class field theory writes the square as a product of integral powers of the embeddings, with exponents given by its labelled weights up to the common reciprocity sign. Under \eqref{eq:toric} these powers can be halved integrally. The ratio of $\xi$ to this halved product has square one and is trivial on smaller units. The character is locally algebraic, hence de Rham. Here the parity test works for every weight because $\epsilon_i\equiv1\bmod 2$ for each sign. The rank-one Fontaine--Mazur theorem \cite[Theorem 2.3.13]{P} gives realization. Conversely an odd exponent is impossible for the square of a de Rham character. Field extension repeats the labels, so the obstruction persists. Transfer works in either direction.
\end{proof}

\begin{cor}[A maximal isotropic subspace suffices]\label{metabolic}
At a vertex suppose, after finite extension, that $V$ has a Galois-stable maximal isotropic subspace $L$ of dimension $n$, that $L\in\mathcal R_F$, and that $\nu$ is geometric. No equivariant complement or splitting into characters is required. Both spinors are realized throughout the chain exactly when every labelled weight of $\nu(\det L)^{-1}$ is even.
\end{cor}
\begin{proof}
Choose an isotropic vector-space complement identifying the hyperbolic space with $L\oplus L^\vee$. In the exterior model, elements of $L$ act by wedge and elements of $L^\vee$ by contraction, with the normalization of the Clifford relations fixed accordingly. The stabilizer of $L$ has Levi $\GL(L)$ and additive unipotent radical $\bigwedge^2 L$. An element $A$ of the Levi acts on the Clifford generators by $A$ and $(A^\vee)^{-1}$. An implementer on spinors is $\bigwedge^\bullet A$. It lies in the even Clifford group, since it preserves parity and normalizes the vector space. Its norm is $\det A$. Indeed the pairing on the exterior algebra obtained by reversing the wedge order in the first factor and taking the top component of the product makes wedge and contraction self-adjoint. It therefore implements Clifford reversal. The implementer scales this pairing by $\det A$. A unipotent element acts by the exponential of exterior multiplication by a bivector, as follows by taking the commutator with contractions. This implementer has norm one by reversal and raises degree in its nonconstant terms.

In detail, if $b\in\bigwedge^2 L$, write $E_b$ for multiplication by $b$. Then $[E_b,\iota_\phi]$ is multiplication by $-\iota_\phi b$, and the next commutator vanishes. Also $[E_b,E_{b'}]=0$ and conjugation by $\bigwedge^\bullet A$ sends $E_b$ to $E_{(\wedge^2 A)b}$. Thus the implementers respect the semidirect product law with this sign convention. Every lift differs from their product by a scalar, since the vectors generate the full endomorphism algebra. Consequently the descending degree filtration is stable, and the degree-zero quotient is a character $\eta$ with
\[
             \eta^2=\nu(\det L)^{-1},\qquad
             \operatorname{gr}^j S=\eta\otimes\bigwedge^j L .
\]
The graded pieces split between the two chiralities by parity, up to exchange. The determinant of $L$ is geometric as the product of the determinants of its realized simple factors. This uses no de Rham assertion for an extension between them. The finite ramification and local algebraicity arguments in Corollary~\ref{toric} apply to $\eta$. If the weights are even, rank-one realization puts $\eta$ in $\mathcal R_F$. Every $\bigwedge^j L$ belongs to $\mathcal R_F$ as a summand of $L^{\otimes j}$. Hence both parity pieces belong to $\mathcal R_F$ by the filtration, even if it is nonsplit. Conversely the degree-zero quotient of one parity piece is $\eta$, so simultaneous realization forces even weights. Theorem~\ref{main} transports simultaneous realization in either direction. For instance $L\oplus L^\vee$ with norm $\det L$ works for any realized $L$, even with noncommuting arithmetic image. The exterior model is classical. Its role here is to provide starting vertices beyond toric fibers.
\end{proof}

\paragraph{A check independent of the starting torus.}
For a de Rham vector with paired weights $\pm w_i$ and de Rham norm of weight $k$ at a label, simultaneous realization implies $k+\sum_i |w_i|$ even. Indeed $S^\vee\simeq S\otimes\nu^{-1}$ by the perfect full-spin pairing (the chiralities may exchange). Thus $S\otimes S\simeq\nu\otimes\bigwedge^\bullet V$. The largest weight on the right is $k+\sum_i|w_i|$. Replace $S$ on the left by the direct sum of its global simple factors with multiplicities. This preserves the class of its tensor square in the Grothendieck group by exactness of tensor products. Restricting to the decomposition group preserves that equality. Both the new left side and the original right side are de Rham, so their labelled weight multisets agree by additivity on subquotients. The maximum on the new left side is twice an integer. We have used no extension closure for de Rham representations.

\section{Two pencils in every degree}
\begin{proof}[Proof of Corollary~\ref{hyper}]
In the parameter projective space of dimension $N$ for degree $d$ forms, the incidence with a marked singular point is a projective bundle of dimension $N-1$. Two distinct singularities give dimension $N-2$ since at two coordinate vertices the first-jet monomials $x_i^d,x_i^{d-1}x_j$ are disjoint for $d\ge3$. At one point the monomials $x_i^{d-2}x_jx_k$ with $j,k\ne i$ independently prescribe the quadratic part. The degenerate Hessian locus thus has dimension at most $N-2$. The locus with a second marked singularity has closure of dimension at most $N-2$ in the first incidence, as does the degenerate Hessian locus. Thus the incidence is generically one-to-one onto its image. The reduced discriminant is a hypersurface, generically with a unique node. There the critical point equations solve by the Hessian and the remaining critical value has differential evaluation at the point.

A line through a smooth parameter cannot be contained in the discriminant. Projection of the discriminant from that parameter is therefore proper and quasi-finite, hence finite, and it is dominant by dimension and generically étale by characteristic zero. Avoid its branch locus and the projected exceptional loci. Each resulting line has only transverse one-node crossings. The opens of possible second points for $X$ and the Fermat hypersurface meet, giving a two-line chain over a finite extension. At a node transversality says that the derivative in the pencil parameter is nonzero at the critical point. Thus the total hypersurface over a small disk there is smooth. Away from the node the projection is smooth by the fiberwise Jacobian criterion. Picard--Lefschetz \cite[(4.1)--(4.2)]{PL} gives an orthogonal reflection in even dimension. Its square is the identity on the full middle cohomology, hence also on the primitive summand, and comparison and density give finite geometric inertia. No smoothness of a common base locus is required for this local argument. The twisted cup product is invariant, and the hyperplane-power section has self-pairing $d\ne0$ over $\qp$, including when $p\mid d$. Its orthogonal complement gives the primitive splitting throughout each link. There is no need to compute the global monodromy group. In particular cubic surfaces require no density exception.

\paragraph{Fermat and the parity sum.}
Set $m=2r+2$ and $f(z)=z+\cdots+z^{d-1}$. Over a field containing the $d$th roots of unity, the primitive space splits under diagonal automorphisms indexed by
\[
    1\le b_i<d,\qquad \sum_i b_i=jd .
\]
Indeed the Griffiths residue basis \cite{Gr} has numerator monomial $\prod x_i^{b_i-1}$ and pole order $j$. The volume form adds one to each exponent. Each distinct eigencharacter occurs once, by the Jacobian ring basis, and comparison gives geometric Galois characters. Indeed characters of $\mu_d^m/\mu_d$ are the tuples modulo $d$ whose sum vanishes modulo $d$, with no further identification of the tuples. The diagonal action is defined over the enlarged field, so each eigenspace is Galois stable. Cup product pairs only inverse characters. The rank-one constituents are de Rham by smooth proper comparison at $p$ and unramified away from a finite set by good reduction. Opposite tuples pair. The weights of the twisted primitive cohomology are $m/2-j$ with multiplicities $[z^{jd}]f^m$, up to reversing all signs. This multiset holds at every label by de Rham comparison. A label can permute the diagonal characters. For the parity calculation one chooses just one weight from each opposite pair at that label. Interchanging a pair changes the sum by an even integer. For even $d$ the unique self-opposite tuple has every entry $d/2$. It is a nondegenerate line, trivial after finite extension, and pairs into a hyperbolic plane with the extra trivial hyperplane-power line after changing frame over the coefficient closure. For odd $d$ there is no self-opposite tuple. Thus both choices have even rank. For even $d$, normalize the extra vector to have norm one over the coefficient closure. The subgroup fixing it in $\SO(V)$ is $\SO(V_{\rm prim})$. Its inverse image is exactly $\GS(V_{\rm prim})$, since the even Clifford algebra of the perpendicular space supplies lifts and contains the scalar kernel. In restriction from rank $2n$ to rank $2n-1$ the last torus coordinate disappears. Each sign pattern on the first $n-1$ coordinates then extends uniquely to each parity. Together with scalar weight one this identifies either restriction with the odd spin module.

The parity sum in \eqref{eq:toric} equals modulo two the integer
\begin{equation}\label{eq:moment}
 A=\tfrac12\sum_{d\mid\sum b_i}\left(\sum_i(b_i-d/2)/d\right)^2
   =\frac{m(d-1)(d-2)}{24d^2}
       \big((d-1)^{m-1}+1-(m-1)d\big).
\end{equation}
Indeed the weights occur in opposite pairs and $w^2\equiv w\bmod2$. To prove the evaluation put $g(z)=\sum_{a=1}^{d-1}(a-d/2)z^a$, $h(z)=\sum_{a=1}^{d-1}(a-d/2)^2z^a$. Then $g(1)=0$ and $h(1)=d(d-1)(d-2)/12$. Summing over the $d$th roots of unity gives $\sum h=0$ and $\sum g^2=-d h(1)$ by pairing $a$ with $d-a$. Sum
\[
      m h f^{m-1}+m(m-1) g^2 f^{m-2}
\]
over those roots and divide by $2d^3$. Use $f(1)=d-1$ and $f=-1$ elsewhere to obtain \eqref{eq:moment}.

\paragraph{Reduction at two.}
For odd $d$, the bracket in \eqref{eq:moment} is $1-(2r+1)d\bmod4$ and is even. If $d\equiv1\bmod4$ then $4\mid d-1$ and the result is even. If $d\equiv3\bmod4$, the result is even for odd $r$ by the factor $m$ and odd for even $r$ since the bracket is then $2\bmod4$. For even $d$, divide the bracket by $d^2$ first. Its integer quotient $Q$ satisfies
\[
                 Q\equiv-\binom{2r+1}{2}=-r(2r+1)\pmod d .
\]
Now $A=(r+1)(d-1)(d-2)Q/12$. For $d\equiv2\bmod4$, $4\mid d-2$ and $(r+1)Q$ is even. For $4\mid d$, $d-2$ has valuation one and $(r+1)Q\equiv-r(r+1)(2r+1)\bmod4$. In the latter case divide the even product $(r+1)Q$ by two before reducing modulo two. Its residue is $r(r+1)/2\bmod 2$ since $2r+1$ is odd. All remaining factors after cancelling the other factor of two are odd units at two. This gives \eqref{eq:hyp} by Corollary~\ref{toric}.
\end{proof}

\begin{center}\small
\begin{tabular}{lrrrl}
\toprule
Example & $d$ & $\rank V$ & $A$ & Allowed $k$\\\midrule
Cubic surface &3&6&0& even\\
Quartic surface &4&22&1& odd\\
Quintic surface &5&52&4& even\\
Septic surface &7&186&20& even\\
Cubic fourfold &3&22&1& odd\\
Sextic fourfold &6&2606&430& even\\\bottomrule
\end{tabular}
\end{center}
The quartic check recovers the familiar K3 parity. In the septic case the two dual half-spin modules have dimension $2^{92}$. For sextic fourfolds the primitive system has odd rank and the extra line is necessary for the even-rank formulation. The result says nothing about algebraic cycles representing individual Hodge classes.

\appendix
\section{Moving Hecke operations in all simple types}\label{app}
We give the rank-independent part of the argument from \cite[Sections 1, 8--9]{Q} with the modifications for non-self-dual labels. Use the notation of Lemma~\ref{simple}. The singleton graph and disk-frame arguments below also occur in \cite[Sections 7 and 10]{Lifts}. We include the details here so the proof can be read independently. Put
\[
 \mathcal A=\mathrm{DMod}_{1/2}(\Bun_H(C)),\qquad
 \mathcal D=\mathrm{DMod}(C),\qquad \mathcal R=\QC(Z).
\]
All categorical tensors are derived. Use the half-twisted de Rham category of \cite[\S1.1]{GR} throughout. Fix a theta characteristic. Its trivialization of the determinant gerbe lets us test holonomicity and geometric origin in ordinary D-modules. The action remains the normalized one, as required by \cite[Remark 1.1.6]{GR}.

\subsection{Recovering the family from the integrated action}\label{sec:ran}
For a finite-dimensional $G$-module $T$ write $\mathcal T\in\mathcal D\otimes\mathcal R$ for the universal local system and $\HH_T:\mathcal A\to\mathcal A\otimes\mathcal D$ for normalized moving Satake. For $D\in\mathcal D$ put $\lambda_D(N)=C^\bullet_{\DR}(C,D\otimes^!N)$. With $\ast$ denoting the spectral action, we use the identity
\begin{equation}\label{eq:average}
  ({\rm id}\otimes\lambda_D)\HH_T(N)
       \simeq L_{T,D}\ast N,\qquad
  L_{T,D}=(\lambda_D\otimes{\rm id})\mathcal T.
\end{equation}
\paragraph{The comparison before integration.}
For $\alpha_N(R)=R\ast N$ and interchange of factors $\tau$ we will prove
\begin{equation}\label{eq:moving}
 \HH_T(N)\simeq \tau({\rm id}_{\mathcal D}\otimes\alpha_N)(\T).
\end{equation}
The integrated formula \eqref{eq:average} follows by applying $\mathrm{id}\otimes\lambda_D$. Recovering the family first keeps the connection in the moving variable. Pointwise comparison alone would also be consistent with an extra line connection.

Use the crystal of categories $\bb=\Rep(G)$ on ordinary Ran obtained from the constant symmetric monoidal category on $C$ as in \cite[\S B.11]{II}. For a finite-type scheme $Y$ mapping to $\ra$, write $\bb_Y$ for its category of sections there. A local-to-global functor $F$ to a category $\mathcal E$ as in \cite[\S11.1.1]{II} has values $F_Y:\bb_Y\to\mathcal E\otimes\mathrm{DMod}(Y)$. Write $\bar F$ for its integral on Ran using compactly supported de Rham cohomology. The recovery formula of \cite[\S\S11.1.4--8]{II} identifies $F_Y$ with
\[
 \bb_Y\xrightarrow{(\mathrm{graph})_!}\bb_{\ra\times Y}
 \simeq \bb_{\ra}\otimes\mathrm{DMod}(Y)
 \xrightarrow{\bar F\otimes{\rm id}}\mathcal E\otimes\mathrm{DMod}(Y).
\]
The first component of the graph is the given map to Ran. Write $\one_Y$ for the !-tensor unit. We use this formula with $Y=C$ mapping by the singleton.

For the first functor apply the local Hecke action to $N$ externally tensored with the !-unit. For the second take local spectral localization followed by $\alpha_N$ on its $\rr$ factor. Both are functors of the required kind by \cite[Theorem-Construction 15.1.7(b), \S\S15.5.1--2 and H.6.1]{II}, restricting from unital to ordinary Ran. The critical notation there agrees with the half-twisted category by \cite[\S9.1, (9.2)]{II}. By \cite[\S\S H.6.8--9]{II} the first integral is the Ran convolution action on $N$. The second is integrated spectral localization acting on $N$, by continuity. Theorem 1.2.4 of \cite{GR} identifies these functors naturally in $N$ and the entire Ran input.

We use this identification before inserting any object from the curve.

\lab{Functoriality check}
For a test $Y$ the first map sends $b\in\bb_Y$ to $b\cdot(N\boxtimes\one_Y)$. It is linear over $\mathrm{DMod}(Y)$ and compatible with restriction since the action is an action of a crystal and !-pullback preserves the unit. The second sends $b$ to $(\alpha_N\otimes{\rm id})\mathrm{Loc}^{\rm spec}_Y(b)$ with the same compatibilities. Integration acts on the last factor only. Thus the same graph direct image is precomposed on both sides of a natural equivalence of integrated functors. In particular the comparison commutes with maps in $N$ and $T$. Testing only skyscrapers on $C$ would lose this information.

\paragraph{Closed extension on the graph.}
Let $\iota:C_{\DR}\to\ra$ be the singleton and $g=(\iota,{\rm id})$. For either functor $F$ just constructed, the formula required is
\begin{equation}\label{eq:graph}
 F_C\simeq (\bar F\otimes{\rm id}_{\dg})\,g_!,
 \qquad g_!:\bb_C\longrightarrow \bb_{\ra\times C}
                   \simeq\bb_{\ra}\otimes\dg .
\end{equation}
The coefficient crystal on the product is pulled back from the first factor. We give the proof because \cite[Remark C.4.11]{II} warns that general pseudo-proper !-pushforward need not satisfy base change.

\paragraph{Compatibility with repetition diagonals.}
Use the presentation by nonempty finite sets and surjections \cite[\S\S B.1.1--3, B.8.4--6]{II}. Sections on $\ra\times C$ are the compatible limit over the schemes $C^I\times C$, with de Rham spaces understood. At each stage extension by the second factor tensors the category by $\dg$. Tensoring with $\dg$ commutes with this limit since $\dg$ is dualizable. The same tensor description for a constant output is legitimate here. The half-twisted $\ac$ is compactly generated by \cite[\S1.6.4]{GR}, hence dualizable. Alternatively take the constant-output identification directly from \cite[\S11.1]{II}. The graph on this chart is the closed immersion
\[
 i_I:C\longrightarrow C^I\times C,\qquad x\longmapsto((x)_{i\in I},x).
\]
Write $\dg_S=\mathrm{DMod}(S)$. For a closed immersion $i:S'\hookrightarrow S$ of finite-type schemes and a crystal with section category $\mathcal M$ on $S$, restriction is $i^!\otimes{\rm id}$ into $\dg_{S'}\otimes_{\dg_S}\mathcal M$. Its left adjoint is $i_!\otimes{\rm id}$ by the projection formula and \cite[proof of Lemma C.4.8, (C.14)]{II}. The unit stays invertible by Kashiwara. These adjunctions commute with maps of crystals by linearity.

A surjection $J\twoheadrightarrow I$ gives a closed repetition diagonal $d:C^I\times C\to C^J\times C$. Since $i_J=d\,i_I$, we have
\[
 d^!(i_J)_!\simeq d^!d_!(i_I)_!\simeq(i_I)_!.
\]
The identifications are coherent by composition of adjunctions, including bijections. Thus the $(i_I)_!$ assemble. Mapping their value into a compatible family gives the limit of maps on $C$ into its graph restriction by the stage adjunctions. This diagram is canonically constant and the index has contractible nerve, since the singleton is terminal in the surjection category. This proves the asserted graph adjunction. The graph restriction at stage $I$ is pullback along $i_I$, identified with the singleton restriction by the unique surjection $I\to\{1\}$. The comparison of adjunctions is the mate of that restriction identity using $d^!d_!\simeq{\rm id}$. There is no base change along an arbitrary pseudo-proper morphism in this verification.

\paragraph{Recovery of the moving action.}
The stage formula makes $F_{\ra\times C}g_!\simeq g_!F_C$, with constant coefficients on the right. Integrating the first factor after the latter graph pushforward is the identity by composition of left adjoints, since $\mathrm{pr}_2g={\rm id}$. On the left the result is $(\bar F\otimes{\rm id})g_!$. For clarity, the last integration is the left adjoint of pullback by the projection on the constant output. Tensoring that adjunction with the identity of $\dg$ gives the indicated partial integral. The unit for the graph followed by the projection is the unit for the identity of $C$, by the triangle identities. Thus the identification is one of functors, with no choice of scalar depending on a test point. This proves \eqref{eq:graph} using closed immersions on schemes.

Evaluate the recovered functors on $T\otimes\one_C\in\Rep(G)\otimes\dg$. Spectral localization on the singleton evaluates the universal flat torsor at the section of the formal disk, whose de Rham space is that of the section. This is $\T$ by \cite[(4.1)--(4.2)]{G}, compare \cite{FR} for the calculation with tests. The automorphic value is $\HH_T(N)$. This gives \eqref{eq:moving} naturally in both variables.

\paragraph{Normalization on the correspondence.}
The automorphic action just used goes through naive Satake of \cite[\S1.2.1]{GR} and the monoidal passage of \cite[\S\S1.5.1--3, 1.6.6, 1.7.6]{II}. The local action in \cite[Theorem-Construction 15.1.7(b)]{II} specifies this composite. We use its description of the action without assuming an oper presentation of the spectral parameter. On a bounded modification stage with projections $p_1,p_2$ to the two bundles and $b$ to $C$, the integrand for a test $D$ is
\[
 p_1^!N\otimes^! K_T\otimes^! b^!D ,
\]
where $K_T$ carries the target twist times the inverse source twist. Pushforward to $(p_2,b)$ retains the point. Integration over $C$ gives \eqref{eq:average} by the projection formula. The description uses the same arrow and half-determinant in the framed calculation below. On the spectral side this is the evaluation and integration of \cite[(4.1)--(4.2)]{G}, compare \cite[proof of Lemma 3.3.2.1, n.~3]{FR}.

Equivalently, given \eqref{eq:average} naturally for every test and every morphism of tests, Verdier self-duality of $\mathcal D$ identifies $\mathcal A\otimes\mathcal D$ with continuous functors $\mathcal D\to\mathcal A$ by the pairing $\lambda_D$. The right side of \eqref{eq:moving} corresponds to $D\mapsto \alpha_N((\lambda_D\otimes{\rm id})\T)$. This explains the force of naturality in the entire test category.

\paragraph{Cohomological shifts.}
Write $V^!$ for the unit-normalized crystal of a flat bundle. On our curve this corresponds to the ordinary local system shifted by $[2]$. Thus $V^!\otimes^!W^!=(V\otimes W)^!$ and integration gives ordinary cohomology shifted by $[2]$. Equivalently the right de Rham complex of the dualizing D-module has its two terms in degrees $-2,-1$. Taking $D=(E^\vee)^![-2]$ gives exactly $L_{B,D}=L$, also in families by the relative de Rham complex at the start of the proof of Lemma~\ref{simple}. The symmetrizer is on this complex, without using any commutativity constraint on geometric modifications.

\subsection{The framed point and two ordered operations}\label{twomove}
First let $a$ be a point of \eqref{eq:support}, take $D_0\in\mathcal A$ and put $K_a=a_*\C\ast D_0$. The point map factors through its closed residual gerbe, with finite stabilizer, and is finite. For every $L'\in\mathcal R$ the projection formula gives a natural equivalence
\[
  \alpha_{K_a}(L')\simeq (L'\otimes a_*\C)\ast D_0
       \simeq a^*L'\otimes K_a .
\]
Here $a^*L'$ is a complex of vector spaces. In particular applying \eqref{eq:moving} gives $\HH_T(K_a)\simeq K_a\otimes_{\rm ext}T_a^!$. This works because $a_*\C$ carries the regular representation on the residual gerbe. Projection to its invariant line before this step would invalidate the formula.

Second, for two ordered operations keep both curve coordinates, with no intervening integration. Write $\Delta:C\to C^2$ for the diagonal. Then
\begin{equation}\label{eq:pair}
 ({\rm id}\otimes\Delta^!)(\HH_{T'}\otimes{\rm id}_{\mathcal D})\HH_T(N)
                 \simeq\HH_{T'\otimes T}(N).
\end{equation}
To see this, take the external product of the two universal systems, multiply the two spectral factors in $\mathcal R$, and apply $\alpha_N$ on the result. This gives the two-operation object by \eqref{eq:moving} and associativity of the action. More explicitly, on pure tensors $D'\otimes L'$ and $D\otimes L$ the two descriptions give
\[
   (L'\ast(L\ast N))\boxtimes D'\boxtimes D,\qquad
   ((L'\otimes L)\ast N)\boxtimes D'\boxtimes D .
\]
The associator is natural in the four entries. By the universal property of the presentable tensor product it therefore defines the comparison on the two external universal objects, with no choice of decompositions into pure tensors. Applying $\Delta^!$ on the curve coordinates is !-tensor. Evaluation of representations on the universal torsor is tensorial in precisely this normalization. This proves \eqref{eq:pair} as an equality up to natural equivalence on the entire diagonal. As a normalization check, $T=\one$ in \eqref{eq:moving} gives $N\boxtimes\one_C$, and $D=x_*\C$ in \eqref{eq:average} evaluates the universal bundle at $x$ with no shift. Both follow from the !-unit and the same pairing. There is no extension from the disjoint locus and no assertion that a fusion comparison is an isomorphism by its fibers.

For $T'=T^\vee$ with $T\ne0$ the unit splits by coevaluation and normalized trace. This holds even when $T$ and $T^\vee$ have different highest weights.
\subsection{The minuscule coefficient}\label{sec:coeff}
Call an operation geometric if it preserves locally bounded holonomic complexes of geometric origin, tested in the theta trivialization on smooth finite-type charts. This includes the same assertion with auxiliary curve factors. A flat line $U$ on an output curve acts by !-tensor with its unit-normalized crystal $U^!$.

\begin{prop}\label{minuscule}
Let $T$ be a minuscule irreducible representation of the simple simply connected group $G$.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item There is a flat line $U_T$ on $C$ for which $\HH_T^0=(U_T^{-1})^!\otimes^!\HH_T$ is geometric. The tensor factor acts on the moving coordinate.
\item The product $U_T\otimes U_{T^\vee}$ has finite order. In particular $\HH_{T^\vee\otimes T}$ is geometric.
\item Even without a specified dense parameter, $U_T$ has finite order and $\HH_T$ is geometric.
\end{enumerate}
\end{prop}
\begin{proof}
Fix one representative and one line for each isomorphism class throughout. For a self-dual label use that same choice on both legs. The geometricity assertion for a finite direct sum of minuscule labels follows from the assertion for each summand. For the trivial representation take the trivial line. Otherwise let $\gamma$ be the highest weight of $T$. Write $\kappa^2=\omega_C$ for the chosen theta characteristic, with $\omega_C$ the canonical line.  Our input is the de Rham, half-twisted spherical category and its action on the affine Grassmannian in \cite[\S\S1.1, 1.5--1.7]{II}. In their notation the geometric group is called $G$. The categories are equivariant, so the auxiliary $\rho(\omega_C)$-twist is accounted for by the quotient identification in \cite[(1.3), \S1.5.8]{II}.

We use two specific facts. First, the functor $\mathrm{Sat}^{\rm nv}$ is monoidal over a single moving point with the relative convolution product. This follows by composing the monoidal functor $\mathrm{nv}$ of \cite[\S1.6.6]{II} with the inverse in Theorem 1.7.2, as in \S1.7.6 there. Use the constant representation with the !-tensor unit on the curve. Second, at a fixed point the image is the spherical intersection complex with label $-w_0\gamma$ for input $\gamma$, by Example 1.7.4 there. Put $\lambda=-w_0\gamma$ for the orbit label throughout. It is minuscule. Its orbit is closed smooth and the coefficient has rank one. The argument does not require self-duality. Here the minuscule condition on a weight of $G$ is precisely the condition that all roots of $H$ pair with the corresponding coweight by $0,\pm1$.

\paragraph{Which gerbe.}
In the terminology of \cite[(9.1), \S6.3.4]{GL}, the additional gerbe is trivial and the half-determinant gerbe remains. Taking the additional gerbe itself to be the half-determinant would instead cancel the twist on the Grassmannian and change the source of Satake \cite[\S\S6.3.5, 9.2.2]{GL}. We never use that substitution. The Pfaffian has parity $\langle2\rho,\lambda\rangle$ modulo two \cite[Remark 1.1.4, n.~7]{II}. It can be odd. All trivializations below concern individual spaces or ordered modifications. They do not identify the ordinary untwisted factorization structure with the twisted one.

\paragraph{The relative determinant in families.}\label{reldet}
Fix the original bundle on the disk and a modification at $x$. Write $\Lambda_0,\Lambda_1$ for the adjoint lattices in the common meromorphic bundle. Set $I=\Lambda_0\cap\Lambda_1$, $A_i=\Lambda_i/I$ and use the convention
\[
 D_{01}=\det A_1\otimes(\det A_0)^{-1}.
\]
This is the ratio of adjoint determinants of cohomology, modified over original. Indeed both bundles contain the same elementary modification with lattice $I$ and the cokernels are the $A_i$ on the graph. The inverse convention dualizes the determinant and its square root.

Use an invariant nondegenerate symmetric form. Its pairing of $A_0$ and $A_1$ modulo regular functions is well defined by integrality on each lattice. In a local coweight frame $\Lambda_1=\operatorname{Ad}(t^\lambda)\Lambda_0$, corresponding root lattices have exponents $0$ and $\langle\alpha,\lambda\rangle\in\{0,\pm1\}$. The $+1$ root in $A_0$ pairs with the $-1$ root in $A_1$ by the coefficient of $t^{-1}$. There is no toral quotient. On a moving graph $\Gamma$, the simple principal parts $\mathcal O(\Gamma)/\mathcal O$ are the normal line $T_C$ pulled back to the graph. In particular, replacing $t$ by $at+O(t^2)$ multiplies the principal-part basis by $a^{-1}$. The calculation in frames proves local freeness, formation under base change and the invariant perfect pairing, since such frames exist locally on the orbit. For $r=\dim H/P_\lambda$ we obtain
\begin{equation}\label{eq:root}
 A_1\simeq A_0^\vee\otimes T_C,\qquad
 D_{01}\simeq(\det A_0)^{-2}\otimes T_C^{\otimes r},\qquad
 R_{01}=(\det A_0)^{-1}\otimes\kappa^{-r}.
\end{equation}
Pullbacks from $C$ are suppressed. This gives an equivariant object $R_{01}^2\simeq D_{01}$ of the root gerbe on the orbit. Changing $\kappa$ by a two-torsion line $B$ changes the displayed root by $B^{-r}$.

The tangent along the orbit is the original adjoint lattice modulo the intersection, namely $A_0$. Thus $(\det A_0)^{-1}$ is the relative canonical line. Formula \eqref{eq:root} agrees with Beilinson--Drinfeld \cite[\S\S4.6.13--4.6.19, (241), (249)]{BD} and Etingof--Frenkel--Kazhdan \cite[Theorem 1.1, (1.2)--(1.3), \S5.4]{EFK}, with $q_2$ fixed and $q_1$ varying. Here $r=\langle2\rho,\lambda\rangle$. Only the minuscule root pairings have been used.

\paragraph{The functor at the moving point.}
Work in presentable D-module categories. Write $\mathrm{1}$ for the !-tensor unit on $C$, $p:\mathcal G\to C$ for the framed one-point Grassmannian and $e$ for its unit section. Let $S$ be the image of $T$ under the normalized spherical functor above. Put
\[
 \Phi:\mathcal D\to\mathrm{DMod}_{1/2}(\mathcal G),\qquad
 \Phi(M)=e_*M\ast S,\qquad K=\Phi(\mathrm{1}).
\]
Here $\ast$ denotes the right convolution action of \cite[\S\S1.5.1--1.5.3]{II}, via the monoidal passage to the non-renormalized category. The relative action is $\mathcal D$-linear, with scalars acting by $p^!$ and !-tensor. Convolving the unit section gives the underlying framed kernel. We use the singleton functor of the monoidal factorization equivalence, including its specialization to each point. Indeed base change of the singleton module functors along $x^!:\mathcal D\to\Vect$ takes $T\otimes\mathrm{1}$ to $T$ \cite[\S\S B.11.6--B.11.8]{II}, takes the section to the point unit and commutes with the action on the framed category. To see this base change on the framed side, tensor the linear adjunction $x_*\dashv x^!$ with the framed category over $\mathcal D$. Its unit stays invertible, and its projector is action by $x_*\C$. By proper base change and projection formula, applied on finite stages and passed through closed embeddings, this is $i_{x,*}i_x^!$ for the inclusion of the fiber. Kashiwara therefore identifies the resulting category with the fiber category, with restriction $i_x^!$. Thus the exceptional curve fibers of $K$ are the fixed-point kernels specified above.

\paragraph{Compactness.}
The maps $\mathrm{1}_{\rm sph}\to S\ast S^r$ and $S^r\ast S\to\mathrm{1}_{\rm sph}$ from representation duality exhibit $-\ast S^r$ as the right adjoint to $-\ast S$. Both act continuously. The gerbe is split at $e$ by the unit, and $e_*\dashv e^!$ is the closed-section adjunction with continuous right adjoint. Hence
\[
 R_\Phi(N)=e^!(N\ast S^r).
\]
By adjunction against filtered colimits $\Phi$ preserves compact objects. In particular $K$ is compact since $\mathrm{1}$ is. On the ind-scheme this means bounded coherent at a finite stage. Indeed the category is the colimit over finite stages along fully faithful closed pushforwards preserving compacts (their !-pullbacks are continuous). Stage compacts generate, and finite cones and retracts can be taken at one common stage.

\paragraph{Scope of specialization.}
The distinction between pointwise and factorization statements is specified in \cite[\S0.4.6]{II}. Theorem 1.7.2 there is a factorization statement, hence gives the equivalence on the singleton and after pullback to the chosen point. The monoidal functor of \S1.6.6 and the framed action of \S1.5.3 there are themselves defined in the factorization setting. Thus we specialize their composite on the unit section. Example 1.7.4 identifies the resulting point object. It would not by itself identify the object on the curve. The input $\Rep(G)$ denotes the constant factorization category of \cite[Appendix B.11.8]{II}, whose singleton is $\Rep(G)\otimes\mathcal D$. Pullback of the sheaf of categories and its action along the singleton and then the point takes composition and the monoidal unit to their restrictions. We use the framed projector calculation for the target. No assertion that equivariantization of an arbitrary category commutes with taking fibers is needed. Also, compactness of $K$ was deduced on the framed space from the continuous adjoint. We have used no implication from almost universal local acyclicity to universal local acyclicity.

\paragraph{Support without assuming holonomicity.}
Off the closed orbit $i:Y\hookrightarrow\mathcal G$ every exceptional curve fiber vanishes. Work on a finite stage containing $Y$ and supporting $K$. Off $Y$ take affine opens trivializing the root gerbe over a curve affine $W$ with étale coordinate $t$. Embed each as a closed subscheme of $W\times\mathbb A^n$ using algebra generators. By Kashiwara and proper base change the pushed complex is coherent and restricts exceptionally to zero at $t=c$ for all $c\in\C$. In left modules this restriction is the cone of $t-c$ up to shift, for the smooth ambient space $W\times\mathbb A^n$, by the two-term resolution of the level divisor as a module over functions. This computation takes place after closed pushforward, without a smoothness assertion on the stage. Thus on each cohomology of affine sections every $t-c$ is invertible. Every nonzero polynomial in $t$ acts invertibly by factorization, making the vector space a $\C(t)$-space. A nonzero vector would span a copy of $\C(t)$ over this field. This contradicts countable dimension by D-coherence, since the $1/(t-c)$ are linearly independent. Hence $K$ is supported on $Y$, as is every $\Phi(M)=p^!M\otimes^!K$.

\emph{Failure test.} On $\mathbb A^1$ the nonzero differential module $\C(t)$ with its usual derivation has zero exceptional fiber at every closed point, since every $t-c$ is invertible.

\paragraph{Reduction to the curve.}
Let $I$ be retwisting by \eqref{eq:root} on $Y$ followed by $i_*$. This continuous fully faithful functor identifies ordinary D-modules on $Y$ with the supported category. Write $\Phi=I\Phi_Y$. In the framing $Y=C\times H/P_\lambda$. Indeed the first congruence subgroup fixes the coweight coset. Conjugation by $t^\lambda$ changes a root exponent by at most one, and the torus directions are unchanged. Normality and transitivity of constant $H$ give the same assertion at every point. Coordinate changes fix the coweight section, since a ratio of parameters is a unit, and commute with constant $H$. This identifies the whole framed orbit over the curve. Let $j:C\times B\hookrightarrow Y$ be the product open for the big cell $B\simeq\mathbb A^r$ containing that section. Set
\[
 F=j^!\Phi_Y,\qquad E(N)=N\mathbin{\otimes_{\rm ext}}\mathrm{1}_B,
 \qquad L(M)=M\otimes^!U .
\]
Here $U$ is the exceptional pullback of $\Phi_Y(\mathrm{1})$ to the coweight section. The root \eqref{eq:root} is equivariant. Pull back the resulting ordinary $H$-equivariance isomorphism using a section of $H\to H/P_\lambda$ on $B$ and the coweight section. This gives $F(\mathrm{1})\simeq E(U)$ before knowing $U$ lisse. Here $\mathrm{1}_B$ denotes the !-unit. By linearity $F\simeq EL$ as module functors.

The functor $E$ is fully faithful. On compact generators this follows from the product formula and $\operatorname{RHom}(\mathrm{1}_B,\mathrm{1}_B)=H^\bullet_{\DR}(B)=\C$. Since $\mathrm{1}_B$ is compact, the calculation extends to arbitrary inputs by colimits.

\paragraph{Dualizability of the coefficient.}
For $M,N\in\mathcal D$ we have natural equivalences of mapping complexes
\begin{align*}
 \operatorname{RHom}(LM,N)&\simeq\operatorname{RHom}(FM,EN)\\
   &\simeq\operatorname{RHom}(\Phi M,I j_{\DR,*} EN)\\
   &\simeq\operatorname{RHom}(M,R_\Phi I j_{\DR,*} EN).
\end{align*}
In the second line one first applies the product open adjunction and then the fully faithful $I$, using $\Phi=I\Phi_Y$. Thus $L$ has right adjoint $R_\Phi I j_{\DR,*}E$. This is an adjunction of $\mathcal D$-module functors. In fact the first comparison uses the product embedding with the fixed object $\mathrm{1}_B$, and the second uses the equivalence onto the supported subcategory and the product of the open adjunction with the identity on $\mathcal D$. The adjunction for $\Phi$ uses the linear closed-section adjunction and the evaluation and coevaluation for relative convolution. In particular these identifications respect the module structures on the units and counits.

An endofunctor of the regular module $\mathcal D$ linear over $\mathcal D$ is tensoring by its value on $\mathrm{1}$. Evaluating the unit and counit on $\mathrm{1}$ therefore gives a dual of $U$ with both triangle identities. Passing to underlying left crystals with the unit sent to $\OO_C$ is symmetric monoidal \cite[\S\S2.4, 5.5]{Crys}. It follows that the underlying complex $V$ over $\OO_C$ is perfect.

\paragraph{An alternative test on differential operators.}
Here is a direct verification of perfection from compactness. The embeddings $I$ and $E$ reflect compactness because they are fully faithful and continuous. Also $j^!$ preserves compactness since its right adjoint $j_{\DR,*}$ is continuous for this quasi-compact open. Consequently $\Phi_Y$, $F$ and $L$ preserve compactness.

Compare the identity-map case of Gaitsgory's universal local acyclicity (ULA) criterion \cite[Definition 3.4.2, Proposition 3.4.10]{Ker}. Use left crystals \cite[\S\S2.4, 5.5]{Crys} normalized so that $\mathrm{1}$ becomes $\OO_C$ and !-tensor gives derived $\OO_C$-tensor with diagonal connection. Write $D_C$ for the sheaf of differential operators. Test $L$ on the compact free left module $D_C$. There is a left $D_C$-linear isomorphism
\[
 D_C\otimes_{\OO_C,\mathrm{right}} V \ \xrightarrow{\ \sim\ }\
 (D_C\otimes_{\OO_C,\mathrm{left}} U)_{\rm diag},\qquad
 P\otimes v\longmapsto P\cdot(1\otimes v).
\]
The subscripts give the scalar action on $D_C$. The target is $L(D_C)$. The map respects balancing, and its associated graded for operator order is the identity by Leibniz. The order filtrations are exhaustive and locally split on the indicated scalar sides, so the argument works termwise for complexes.

Locally $D_C$ is free on the right over $\OO_C$ with basis the powers of a coordinate derivation. Hence the cohomologies on the left are $D_C\otimes_{\OO_C}\mathcal H^a(V)$. The free module is compact since maps from it compute quasi-coherent derived sections on the quasi-compact separated curve. By compactness on the right these cohomologies vanish outside a finite range and are locally finitely generated over $D_C$. Faithful flatness gives boundedness of $V$. Write local generators as finite sums of pure tensors. Their second factors generate $\mathcal H^a(V)$ over $\OO_C$, since induction kills the quotient by their span and is faithful. Thus $V$ is bounded coherent, hence perfect on the smooth curve. The test on $D_C$ uses compactness preservation for \emph{all} compact inputs, not merely compactness of $U$. The distinction matters since a holonomic module supported at a point is compact as a D-module while its underlying module of functions need not be coherent.

\paragraph{From perfection to lissity.}
For $x\in C$, first restrict to the curve fiber and then to the coweight point. Transitivity of !-pullback identifies the result with $x^!U$, whose underlying complex is $k(x)\otimes^{\mathbb L}_{\OO_C}V$ in our normalization. These are lines in a common degree by fixed-point Satake and smoothness of the closed orbit of fixed dimension. In a finite free model at a closed point, cancel every unit entry of a differential. The remaining differentials vanish modulo the maximal ideal, so just one free summand of rank one remains. This holds locally and the opens cover $C$. The single cohomology line inherits its flat connection. Translates of the big cell give lissity on $Y$. Since $H/P_\lambda$ is simply connected and $Y$ is proper, Riemann--Hilbert identifies the resulting rank-one connection with a pullback from $C$. Write $U_T$ for that curve line with the shift removed.

\emph{Failure test.} Even compact holonomic objects can have the required exceptional fibers and a singularity. For the open $b:C-\{x\}\hookrightarrow C$ and closed $a:\{x\}\hookrightarrow C$, the Verdier dual of $b_!\C\oplus a_*\C$ has line costalks in degree zero but is singular since the original has zero specialization to a nearby point.

\paragraph{Descent from an actual disk frame.}
We now separate the line from the rest of the global coefficient. Use the category with the half-determinant gerbe and trivial additional gerbe \cite[(9.1), \S9.5.1]{GL}. The global modification groupoid maps to the local one by restriction to the disk, with both squares Cartesian in \cite[(10.2)]{II}. This is the full groupoid. Its formal completion (10.3) alone would lose the nonidentity orbits. On a minuscule support, holding either bundle and the moving point fixed gives a flag variety, with opposite orientation for the reversed projection.

\lab{A disk frame over a finite-type base}
For a smooth finite-type chart of the target bundle, point and any auxiliary factors, denote its pulled-back modification space by $M$. It is a smooth proper flag bundle over the chart. The coefficient on $M$ is the restriction of the spherical kernel via the local groupoid, in the ratio twist. In the right convolution convention the frame trivializes the original bundle of the arrow, whose adjoint lattice is $\Lambda_0$ in \eqref{eq:root}. Choose it over $M$ itself if necessary. Reversing the arrow would exchange the two projections and dualize the label.

Such a frame exists over an affine \'etale refinement of $M$ of finite type. Indeed the restriction of the bundle to the graph is a torsor for the smooth group $H$, hence admits sections \'etale locally. Over each affine chart extend the section successively to the nilpotent thickenings of the graph. Each thickening is affine and the torsor on it is smooth affine, so formal smoothness gives the lifts. Their compatible system is a map to the formal frame torsor. After this pullback, the kernel is read on the framed orbit by the definition of the Hecke action \cite[\S\S1.5,10.1.2,15.1.7,15.5.1]{II}. This calculation requires no direct image along the space of all frames.

\lab{What descends}
Write $\HH_T^0$ for the operation obtained by tensoring the moving output with the inverse flat line $U_T^{-1}$ in !-normalization. In frames, in the intrinsic root $R_{01}$, the coefficient after removal is shifted constant. In the bundle trivialization $R_{01}$ differs from the ratio of the two bundle roots by a $\mu_2$-torsor, by the two modification sequences. Thus after the indicated \'etale pullback the coefficient is a shifted algebraic sign line. The coefficient is therefore a shifted flat line by ordinary \'etale descent. The descent isomorphism may still contribute monodromy.

On each connected chart component take a dominating \'etale chart and shrink to a dense open with a finite \'etale multisection. This is possible by taking the closure of a point over the generic point and shrinking. Compose with the sign cover. The pulled-back line is algebraically trivial with connection. Trace therefore splits the line on the open from the direct image of the unit by a finite \'etale map. This proves geometric origin by \cite[Definition 5.1.2.1]{F}. The use of an algebraic trivialization matters here. A connection $d-dx$ on the affine line has trivial analytic monodromy and is irregular at infinity.

\lab{Compatibility with frames}
The map to the local groupoid pulls back both the coefficient and the relative determinant. After a chosen frame this map lifts to the framed Grassmannian, so transitivity of exceptional pullback gives precisely $K$ there. The choice of flag projection for integration leaves this arrow unchanged. In particular this identification requires no agreement of the two normalization lines on opposite orbits.

\paragraph{A norm check on descent.}
The trace argument suffices for geometric origin. In fact a flat algebraic line trivialized over a degree-$n$ finite \'etale cover of a dense open of a smooth connected chart has trivial $n$th tensor power on the chart. Take the norm of the horizontal section. Locally along any prime divisor write the resulting rational horizontal section as $f$ times a regular frame of the power. Then $df/f$ is a regular one-form by horizontality. Its residue is the order of $f$, which must be zero. Normality extends the section and its inverse everywhere.

\lab{Action on charts}
In the chosen gerbe trivializations the operation on the target chart is computed by pulling the input to $M$ along the other bundle projection, !-tensoring with the coefficient, and properly pushing along the flag projection. This is the defining pull-tensor-push action in \cite[\S9.5.1]{GL}, restricted via the Cartesian diagram (10.2) of \cite{II} and proper base change. The same description holds for a chain by iterating the formula and the projection formula. The order of its factors is fixed. With the line removed all three operations preserve bounded holonomicity and geometric origin by \cite[Proposition 5.1.7.1]{F}.

For precision, a finite-type test into the source stack can be compared with a smooth finite-type atlas of a quasi-compact open containing its image. The comparison has \'etale local sections after smooth base change to the test. Geometric origin checked there descends by stratifying the test into smooth locally closed pieces admitting finite \'etale multisections of the refinement. On each piece use trace and then glue by the open-closed triangles. Finitely many strata suffice by noetherian induction. Holonomicity and boundedness are local in this calculation. In particular the argument works with additional curve factors and on the non-quasi-compact bundle stack.

This proves part (i). In particular the computation applies to the coefficient with $U_T$ removed. This avoids any assumption that tensoring with an arbitrary flat line preserves geometric origin.

\paragraph{Two legs suffice for the adjoint.}\label{diagonal}
Write $P_T=U_T\otimes U_{T^\vee}$. Apply the operations of part (i) in two independent coordinates, then pull back along the diagonal. By \eqref{eq:pair} the result on $N$ is
\begin{equation}\label{eq:product}
 ({\rm id}\otimes\Delta^!)(\HH_{T^\vee}^0\otimes{\rm id})\HH_T^0(N)
 \simeq (P_T^{-1})^!\otimes^!\HH_{T^\vee\otimes T}(N).
\end{equation}
Each leg contributes one inverse line. In the chosen theta trivialization take $N$ to be the dualizing unit on the bundle stack. It is locally geometric and has exceptional fiber $\C$ at any bundle. The unit summand of $T^\vee\otimes T$ gives, after restriction to such a bundle, a retract $(P_T^{-1})^!$ of a geometric complex on $C$. The line is therefore geometric. By \cite[Corollaire 4.2.9(a)]{Del}, the connected algebraic monodromy of its smooth projective witness on a dense open is semisimple. The stabilizer of a subquotient flag is closed, so the character on this line factors through the component group, and the open surjects on $\pi_1(C)$. Thus $P_T$ has finite order. Restoring this finite line in \eqref{eq:product} proves part (ii). This completes the input needed for Lemma~\ref{simple}.

\paragraph{Individual lines without a dense parameter.}
To prove part (iii) without a dense parameter, set $m=\dim T$. Define $\mathcal F_j$ to be $\HH_{T^{\otimes j}}$ tensored in its output with $(U_T^{-j})^!$. The initial operation $\mathcal F_1$ is geometric by part (i). If $\mathcal F_j$ is geometric, apply $\HH_T^0$ with its output coordinate still independent of the previous one and take the diagonal. By \eqref{eq:pair} the result is $\mathcal F_{j+1}$. Thus the induction needs only binary diagonals and no symmetry constraint on modifications. At $j=m$, antisymmetrization in $\Rep(G)$ splits off $\det T=\one$. Use the same dualizing unit and bundle test as above to obtain $(U_T^{-m})^!$ as a geometric retract. The rank-one argument shows that $U_T^{-m}$, and therefore $U_T$, has finite order. Restoring $U_T$ gives part (iii). Lemma~\ref{simple} instead takes the determinant of the extracted local system in \eqref{eq:detline}.

\end{proof}

\section{Checks, related work and scope}
\paragraph{Scope.}
The argument uses the unramified de Rham theorems cited in Appendix~\ref{app}. The two extractions share the same identification of the moving operation. Their agreement tests the selection step only. The arithmetic transfer in the first assertion of Theorem~\ref{transfer} can be read independently.

\paragraph{Spectral support.}
Applying \eqref{eq:support} directly to a reducible vector system fails. Two different rank-two systems sharing a line can pass the Hom test. The adjoint of a product is also reducible. Using the simple Lie ideals individually repairs both defects. For a simple group of type $D_4$ an adjoint test cannot distinguish the three eight-dimensional labels. Splitting at a chosen residual gerbe before acting keeps the prescribed lift. Passing merely to a trivial stabilizer character would destroy the projection formula, as tensoring the unit of $\Rep(\mu_2)$ with the sign shows.

\paragraph{Moving normalization.}
The singleton graph in \eqref{eq:graph} retains the connection. The framed calculation uses the same half-twisted operation. The inverse lines in \eqref{eq:product} can cancel even if each has infinite order. For example a character of the curve group sending one generator of the abelianization to $2$ and the others to $1$ has infinite order, although its product with its dual is trivial. Equation \eqref{eq:detline} uses a single label after extraction. For odd $n$ the dual half-spin label in rank $2n$ has the opposite parity, so one cannot assume self-duality in this calculation.

\paragraph{Arithmetic and geometry.}
The evaluation from $S\otimes\Hom_N(S,H)$ can have a kernel when $S$ has multiplicities. Equation \eqref{eq:evaluation} reverses the Hom and uses surjectivity. Taking arithmetic invariants in that Hom would also fail, for instance for a nontrivial constant twist. In Lemma~\ref{test} evaluating a witness at a deleted point would be invalid. Formula \eqref{eq:section} uses ordinary direct image of the dual before restriction. For a two-dimensional unipotent Jordan block the quotient onto the last coordinate kills the entire invariant line. The dual of this quotient injects into the invariants of the dual. A square root of cyclotomic on a sufficiently small open subgroup has half-integral weight. Realizing the square cannot remove this obstruction. A direct pencil of diagonal hypersurfaces can become isotrivial after extracting roots. More seriously it can hit non-nodal boundary points. Two general directions suffice without a density assumption.

\paragraph{Relation to earlier work.}
Langer--Simpson \cite{LS} give the basic closure statements and explicitly ask about the converse for tensor factors. Finite-cover lifting is classical, compare \cite[Lemma 2.6]{LS}. Patrikis \cite{PM,PH} treats middle convolution and rigid Hecke lifting, explicitly including half-spin labels in \cite[p.~22, n.~15]{PH}, and Tang \cite{T} constructs special spin-valued examples. For good reduction of lifts see \cite{PG}. F\ae rgeman \cite[Theorems 1.1.3.1 and 5.2.8.1]{F} obtains rigid motivicity on curves. Step 2 of the latter uses an isolated parameter. The final moving operation and point evaluation are already in \cite[\S5.2.9]{F}. Here \eqref{eq:support} gives finite support to an averaging complex at parameters with nonzero deformation spaces. The averaging calculation is already in Frenkel--Ng\^o \cite{FN} and Gaitsgory \cite{Bo}. The moving localization formula is in F\ae rgeman--Raskin \cite{FR}. The determinant root is related to \cite{BD,EFK}. We use the half-twisted de Rham result \cite{II}, without appealing to the general twisted Satake argument discussed in \cite[Appendix C.3.5--6]{Zhao}. Meng--Wu \cite{MW} address privileged rank-three systems. None of the present results purports to establish motivicity merely from arithmeticity or integrality.

The finite-support construction for the vector system and the diagonal test appeared in \cite{Q}. Its Lemma~3 already proves transfer for absolutely irreducible geometric restriction, with a global subquotient conclusion. Theorem~\ref{transfer} here allows arbitrary geometric multiplicities and permutation of types, and asserts realization of simple constituents at closed points. In particular it does not assert that the original extension classes occur in a smooth projective cohomology group.

Litt \cite[Proposition 3.1.7]{Litt} proves arithmeticity by spreading a geometric witness. Kerz's external tensor argument \cite[Lemma 6.2]{Pet} assumes a relative Fontaine--Mazur conjecture on a product. Liu--Zhu \cite[Theorem 1.1 and Remark 1.1]{LZ} propagate the Fontaine--Mazur local conditions and formulate a further question about the generic stalk. We require both a cohomological geometric restriction and a realized starting fiber in the constituentwise sense. Patrikis \cite[Theorem 3.14]{PG} controls lifting with prescribed Hodge data and good reduction. Our application concerns actual occurrence of the simple spin constituents in cohomology at a fixed prime, given an appropriate deformation chain.

The subsequent papers \cite{Open,Lifts} address open bases and lifts in motives. Theorem~1 of \cite{Lifts} uses the same hypersurface parity for a stronger family statement. Its proof uses the projective argument revisited in Sections 7--12 there. Its Theorem~2 uses the open-curve input of \cite{Open}. Neither the ramified comparison nor the motivic lifting theorem enters the present proof.

\paragraph{Reproduction.}
Run \texttt{python3 -I Orthogonal-checks.py} with assertions enabled. The tests include singleton and diagonal calculations in finite models, invariant-space evaluation at deleted points, pencil jets, root lattices, center characters, triality, a Koszul calculation, surface-group lifting obstructions, a braided puncture and a nonsplit quotient. They check Clifford reversal and the isotropic filtration through rank ten, compare independent counts with \eqref{eq:hyp} and \eqref{eq:moment}, check full-spin characters, test the finite support calculation on split complexes and exercise the multiplicity argument with explicit matrices. The additional script \texttt{Two-leg-checks.py} tests the sign of the determinant twist, cancellation for inverse characters and the binary induction in Proposition~\ref{minuscule}. The script \texttt{Arithmetic-checks.py} checks the multiplicity and inertia arguments, the maximum-weight obstruction and the hypersurface counts by inclusion--exclusion. These computations cannot verify the underlying equivalences, étale comparison or motivic realization.

\paragraph{Provenance.}
ChatGPT (OpenAI) generated most of the text and verification code. The author reported no part personally checked and understood for the first version. The present revision has not been externally refereed or formally verified.

\noindent\textbf{Author information.} Christopher D. Long,
\href{https://orcid.org/0009-0002-7614-381X}{ORCID 0009-0002-7614-381X},
\href{https://hexagonmath.org/users/user_e6a5337d-f0eb-40d3-a2e8-5c4b8666c014}{Hexagon profile}.

\begingroup\small\raggedright
\endgroup
\end{document}